\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\title[Lefschetz projectors and rational point symbols]{Lefschetz projectors, translation filtrations and rational point symbols on abelian varieties}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}
\subjclass[2020]{Primary 14C15, 14K05. Secondary 14C25, 14C30, 14M17}
\keywords{Chow motives, Lefschetz projectors, homogeneous spaces, Pontryagin products, elliptic curves}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\LG}{\operatorname{LG}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Hdg}{\operatorname{Hdg}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Alg}{\operatorname{Alg}}
\newcommand{\PP}{\mathbb P}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\ind}{\operatorname{ind}}
\newtheorem{introcorollary}[introtheorem]{Corollary}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Lefschetz projectors, translation filtrations and rational point symbols on abelian varieties}}
\begin{document}
\begin{abstract}
We study splittings by divisor correspondences on abelian varieties. For complex abelian varieties of Picard number one we classify rational homogeneous targets for which a transpose graph admits such a splitting. The exceptional tests involve even quadrics and the Lagrangian Grassmannian of three-planes. We characterize prescribed Tate splittings by translations and identify radical powers for composition with the divisor weight filtration over a field. Up to the dimension of the variety, vanishing of these powers is equivalent to vanishing of Pontryagin powers of the rational point augmentation ideal on the square. This yields a finite detection theorem, bounds by rational rank and alternating symbol tests on elliptic products. We separate an application requiring an external degree assertion from unconditional torsion-fibre and rank-two examples.
\end{abstract}
\maketitle
\begingroup\small\tableofcontents\endgroup
\section{Introduction}
A projector in the algebra of divisor correspondences has two aspects. Its weight-zero image imposes restrictions on the possible target. Its positive-weight components encode changes of the inclusion and retraction that are invisible to cohomology. Translation connects the two questions and gives a third test in terms of rational points.

Theorems~\ref{A}--\ref{E} concern existence, specified splittings and cancellation. Theorem~\ref{filtration} and Corollary~\ref{ground} provide the filtration used in Theorems~\ref{uA} and~\ref{uB}. The point-symbol applications follow in Corollary~\ref{uC} and Theorems~\ref{uD} and~\ref{uE}. We use rational Chow coefficients throughout. We specify complex ground fields in the Hodge arguments and return to an arbitrary field for the algebra of correspondences and the point tests. The isogeny-class separation over the rationals has an additional stated hypothesis.
\subsection{Existence and prescribed inclusions}
Kahn asks when the projector exhibiting a smooth projective motive as a summand of an abelian motive belongs to the algebra generated by divisors \cite[Question~6.3]{Kahn}. The graph case requires one to keep track of the particular inclusion furnished by a rational map. We first ask for the existence of a map and a retraction with this property, allowing both to vary. We then fix the inclusion and test the resulting Chow projector. The simplicity variant answered negatively by O'Sullivan in Kahn's discussion concerns a different quantifier.

For even quadrics the earlier criterion \cite[Theorem~18.2]{previous} gave the answer for commutative endomorphism algebra. A missing possibility is that the Lefschetz group preserves a plane of algebraic classes but acts on one of its lines by a sign. We identify that sign and show that it can actually occur in Chow graph projectors. We then determine all rational homogeneous targets to which the same issue applies. The link with Hodge theory uses the quaternionic classes studied by Abdulali \cite{Abd} and by van Geemen and Verra \cite[\S4]{VV}. Their construction of classes and their algebraicity results for Pryms precede this work.

\subsection{Notation and conventions}
We work over $\C$ with rational coefficients in Chow groups, motives and singular cohomology. Write $A$ for an abelian variety of dimension $g\ge1$, $D=\End^0(A)$ for its rational endomorphism algebra, $\rho$ for its Picard number, and $\theta$ for a symmetric very ample divisor, also denoting its class by $\theta$. We use contravariant Chow motives. For $X$ smooth projective of dimension $d$ and $f:A\dashrightarrow X$ dominant, write $j_f:h(X)\to h(A)$ for the transpose of the graph closure. Its action on cycles is denoted by $f^*$, without assuming multiplicativity. We seek a retraction $r$ such that
\[
 rj_f=1_{h(X)},\qquad j_f r\in\mathsf L^g(A\times A),
\]
where $\mathsf L$ is the rational Chow subalgebra generated by divisors. We call this a Lefschetz splitting of the graph.

Put $V=H^1(A,\Q)$, let $\psi$ be the alternating form from the polarization and put
\[
 H=\operatorname{Cent}_{\operatorname{Sp}(V,\psi)}(D).
\]
We use pullbacks, hence technically the opposite algebra acting on $V$. For a definite quaternion algebra over $\Q$ with canonical conjugation this is again the same algebra. Write $H^\circ$ for the identity component. On powers the action is diagonal. Put $\Alg^i(Y)=\mathrm{im}(\CH^i(Y)\to H^{2i}(Y,\Q))$. When $\rho=1$ and $D$ is noncommutative, we will see that $g$ is even and that $H_\C$ is the full orthogonal group in $g$ variables. In that case let
\[
 W_A=\{x\in H^g(A,\Q): hx=\det(h)x\text{ for }h\in H_\C\}.
\]
Here $\det$ refers to the $g$-dimensional orthogonal representation, not the action on $V$. It is the sign of the component and therefore defined over $\Q$. This is the space of quaternionic classes.

\subsection{Main results}
A rational homogeneous variety means $X=G/P$ with $G$ connected complex semisimple and $P$ parabolic. Set $b_i(X)=\dim H^{2i}(X,\Q)$. We call the following the quaternionic condition on the source:
\begin{equation}\label{quat}
 \rho=1,\qquad D\ \text{noncommutative},\qquad
 W_A\cap\Alg^{g/2}(A)\ne0 .
\end{equation}
The last clause can equivalently be imposed on all of $W_A$.

\begin{introtheorem}[Homogeneous targets]\label{A}
Let $\rho=1$ and $1\le d=\dim X\le g$ for a rational homogeneous variety $X$. A dominant rational map $A\dashrightarrow X$ with a Lefschetz splitting of its graph exists precisely in the following cases:
\begin{enumerate}
\item $b_i(X)=1$ for every $0\le i\le d$.
\item Condition~\eqref{quat} holds and
\[
 d=g=2p,\qquad X\simeq Q^{2p}\quad\text{or}\quad
 d=g=6,\qquad X\simeq\LG(3,6).
\]
\end{enumerate}
Here $Q^{2p}$ is a smooth quadric, and $\LG(3,6)$ parametrizes maximal isotropic subspaces for a symplectic form. In case (2) the possible middle Betti images for these splittings are exactly
\[
    \Q\theta^p\oplus\ell,\qquad \ell\in\PP(W_A)(\Q),\quad p=g/2.
\]
\prooflink{finish}
\end{introtheorem}

For the targets with two middle classes we also determine when a splitting exists with no requirement on the projector. The existence assertion for quadrics without that requirement is recalled from \cite{previous}.

\begin{introtheorem}[Two middle classes]\label{B}
Let $X=Q^{2p}$ with $p\ge1$ or $X=\LG(3,6)$ with $p=3$, and $2p\le g$. For arbitrary $\rho$ the following are the respective criteria for the existence of dominant rational maps $A\dashrightarrow X$:
\begin{align*}
 \text{split transpose graph}\quad&\Longleftrightarrow\quad
         \dim\Alg^p(A)\ge2,\\
 \text{Lefschetz graph splitting}\quad&\Longleftrightarrow\quad
 \rho\ge2\ \text{or}\ \bigl(g=2p\text{ and \eqref{quat} holds}\bigr).
\end{align*}
In the first assertion every rational plane in $\Alg^p(A)$ containing $\theta^p$ occurs as the middle image.
\prooflink{finish}
\end{introtheorem}

A single sign class on a power suffices to transfer this result to the entire connected invariant algebra. Denote by $\Hdg(A)$ the smallest rational algebraic subgroup containing the Hodge circle on $V$. The circle acts by $z$ and $\bar z$ on $H^{1,0}$ and $H^{0,1}$ for $|z|=1$.

\begin{introtheorem}[A graph test on all powers]\label{C}
Suppose $\rho=1$ and $D$ is noncommutative. The following are equivalent:
\begin{enumerate}
\item $A\dashrightarrow Q^g$ admits a dominant graph with a Lefschetz splitting.
\item On some $A^n$, some algebraic class fixed by $H^\circ$ is not fixed by $H$.
\item In every degree on every power, one has
\[
 H^{2i}(A^n,\Q)^{H^\circ}\subseteq\Alg^i(A^n)\qquad(n\ge1).
\]
\end{enumerate}
If $\Hdg(A)=H^\circ$, these conditions are equivalent to the rational Hodge conjecture on all powers of $A$.
\prooflink{powers}
\end{introtheorem}

Our next result fixes the inclusion and, if desired, its retraction.
For a finite-dimensional rational $H$-module $U$ define the following
space of linear maps into Chow groups:
\[
 \mathcal T_i(U)=
 \operatorname{span}_{\Q}
 \left\{\,u\longmapsto d\cdot t_a^*\widehat{\phi(u)}\,\right\}
    \subseteq\operatorname{Hom}_\Q(U,\CH^i(A)).
\]
Here $0\le j\le i$, $d\in\mathsf L^{i-j}(A)$, $t_a$ denotes
translation by $a\in A(\C)$, and
$\phi:U\to H^{2j}(A,\Q)$ is $H$-equivariant with image in
$\Alg^j(A)$. A hat denotes the symmetrically distinguished Chow
lift of an algebraic Betti class, as recalled in Section~\ref{translate}.
No action of $H$ on arbitrary Chow cycles is assumed.

For a split inclusion of a finite direct sum of Tate motives into
$h(A)$ let $U_i$ be its degree-$2i$ Betti image. The actual Chow
columns are then a linear map $c_i:U_i\to\CH^i(A)$ lifting the
inclusion. A chosen retraction similarly has rows
$r_i:U_i^\vee\to\CH^{g-i}(A)$, paired dually with the columns.
This convention uses the column basis on $U_i$ and its dual basis
on $U_i^\vee$.

\begin{introtheorem}[Prescribed Tate summands]\label{D}
For any complex abelian variety, a Lefschetz retraction of this
inclusion exists precisely when all $U_i$ are $H$-stable and
$c_i\in\mathcal T_i(U_i)$ for every $i$. For a specified retraction
the associated projector is Lefschetz precisely when these conditions
hold and $r_i\in\mathcal T_{g-i}(U_i^\vee)$ for every $i$.
\prooflink{translate}
\end{introtheorem}

This replaces a test for differences of correspondences on $A^2$
in \cite[\S5]{previous} by simultaneous tests on $A$. They apply to
every split graph inclusion of a cellular target. In the quaternionic
case of Picard number one they separate the usual divisor polynomials
from translates of the quaternionic cycles.

For arbitrary summands, Theorem~\ref{filtration} supplies a test
in Chow by degree blocks. The radical of the divisor correspondence
algebra under composition has nilpotence index exactly $g+1$.
Its $r$th power consists of the blocks of this algebra that lower
cohomological degree by at least $r$ in the Chow motive. The
result makes explicit the allowed corrections to a distinguished
projector, even though membership still involves rational equivalence.
Corollary~\ref{ground} extends the block test and filtration formula to arbitrary ground fields. The sharp index over $\C$ need not persist.

Changing the ambient abelian variety by taking a product might allow a retraction mixing the two factors. This possibility can be decided without assuming that the retraction is an exterior product. For a split inclusion $j:M\to h(A)$ of a rational Chow motive, a Lefschetz splitting means a left inverse $r$ with $jr\in\mathsf L^{\dim A}(A^2)$.

\begin{introtheorem}[Tensor cancellation]\label{E}
Let $j_i:M_i\to h(A_i)$, $i=1,2$, be split inclusions with nonzero Betti images over $\C$. Then $j_1\otimes j_2$ admits a Lefschetz splitting if and only if both $j_i$ do. The equivalence holds also for prescribed retractions $r_i$ and their tensor product. For $M_i=h(X_i)$ with $X_i$ nonempty smooth projective, no preliminary splitting assumption is needed in the existence assertion.
\prooflink{cancel}
\end{introtheorem}

In particular this applies to products of graph closures, including products with a noncellular target and self-powers. We normalize a split inclusion by a distinguished projection onto its cohomological image. After normalization, one off-diagonal Chow morphism measures the displacement of the subobject. We identify the radical power in which this morphism first occurs under tensor product. Proposition~\ref{fiber} then compares actual graphs with identical Betti maps. These statements refine the projector tests in \cite[\S\S3,8]{previous}.

\section{Strategy for constructing and testing projectors}
The obstruction uses the sizes of algebraic subrepresentations in one copy of the source. For the converse, a parametrization by two projective spaces separates the two middle classes. Prescribing a single Segre component controls their plane. The separate degree bound in each projective factor keeps all higher Segre terms out of the computation. The transfer uses a sign class twice. The translation results have a separate proof using divisor correspondences. We use Milne's invariant theorem \cite[Theorem~3.2]{Milne}, O'Sullivan's distinguished section \cite[Theorem~6.2.5 and Corollary~6.2.6]{OS}, and the Rosati description of the N\'eron--Severi group \cite[Proposition~17.2 and Theorem~17.3]{AV}. The Schubert and word calculations use \cite[\S2]{RS} and \cite[\S2.4, Theorem~3.3.1]{BB}.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={align=center,font=\small},
 n/.style={draw,rounded corners=2pt,inner sep=4pt,text width=35mm},
 e/.style={n,draw=citeblue,dashed},m/.style={n,thick,fill=black!6},
 a/.style={-Stealth,semithick}]
\node[e] (h) at (0,0){Rosati and invariants\\\cite{AV,Milne,VV}};
\node[e] (q) at (5,0){Segre prescription\\\cite[Lemma 16.2]{previous}};
\node[e] (r) at (10,0){Root and flag data\\\cite{RS,BB,Bourbaki,Kuz}};
\node[n] (d) at (0,-1.55){Lemma~\ref{groups}\\Algebraic subspaces};
\node[n] (p) at (5,-1.55){Lemmas~\ref{incidence}, \ref{blocks}\\Incidence \cite{Fulton}};
\node[n] (s) at (10,-1.55){Lemma~\ref{flags}\\Schubert multiplicities};
\node[e] (o) at (0,-3.1){Chow lifts and duality\\\cite{OS,Milne,Lieberman}};
\node[n] (t) at (5,-3.1){Proposition~\ref{make}\\Prescribed planes};
\node[m] (b) at (5,-4.65){Theorem~\ref{B}\\Two middle classes};
\node[m] (a) at (10,-4.65){Theorem~\ref{A}\\Homogeneous targets};
\node[m] (c) at (0,-4.65){Theorem~\ref{C}\\All powers};
\draw[a](h)--(d); \draw[a](r)--(s); \draw[a](p)--(t);
\draw[a](q.east)--++(.38,0)|-([yshift=0.28cm]t.east);
\draw[a](o)--(t);
\draw[a](d.south east)--(t.north west);
\draw[a](t)--(b); \draw[a](s)--(a);
\draw[a](b)--(a); \draw[a](b)--(c);
\draw[a](d.west)--++(-.32,0)|-(c.west);
\draw[a](o)--(c);
\node[n] (act) at (5,-6.2){Translation\\Lemmas~\ref{act}, \ref{paired}};
\node[m] (crit) at (10,-6.2){Theorem~\ref{D}\\Fixed summands};
\draw[a] (o.south east) -- ++(0.32,-0.32) |- (act.west);
\draw[a] (act)--(crit);
\node[m] (rad) at (5,-7.7){Theorem~\ref{filtration}\\Radical powers};
\node[e] (radin) at (0,-7.7){Composition \cite{Kahn}\\Weights \cite{Beauville}};
\draw[a](radin)--(rad);
\node[m] (can) at (10,-7.7){Theorem~\ref{E}\\Tensor cancellation};
\draw[a](rad)--(can);
\end{tikzpicture}
\end{center}
Thin boxes are internal results, heavy boxes are the main conclusions and dashed boxes record external inputs. Lemma~\ref{groups} also gives the necessity in Theorems~\ref{A} and \ref{B}. The one-column case in Theorem~\ref{A} uses Lemma~\ref{incidence} directly.

\section{Algebraic subspaces at Picard number one}
By Milne's theorem the $H$-invariants on every power are exactly the divisor polynomials in cohomology. The K\"unneth isomorphism and duality therefore identify degree-preserving equivariant endomorphisms of cohomology with the actions of divisor correspondences. We can also choose symmetric divisors as representatives, by averaging under inversion. For this argument $H$ includes all its components.

\begin{lem}\label{groups}
Suppose $\rho=1$. Let $U\subseteq\Alg^i(A)$ be an $H$-subrepresentation containing a vector with nonzero pairing against $\theta^{g-i}$. Then
\[
 U=\Q\theta^i\oplus U',\qquad U'=0\quad\text{if }2i\ne g.
\]
In middle degree a nonzero $U'$ has dimension two if $D$ is commutative. Otherwise $D$ is a definite quaternion algebra over $\Q$, $U'\subseteq W_A$, and
\[
 \dim W_A=g+1,\qquad \theta W_A=0,\qquad W_A\subseteq\Alg^{g/2}(A)
                   \text{ if }U'\ne0 .
\]
The cup pairing is nondegenerate on $W_A$.
\end{lem}
\begin{proof}
The Rosati involution $*$ has fixed space $\Q$ by \cite[Proposition~17.2]{AV}. Thus $x^*x$ is a positive rational scalar for $x\ne0$ by Rosati positivity. In the skew space, $-(xy+yx)/2$ is a positive definite rational inner product. Two nonzero orthogonal skew vectors $a,b$ anticommute, and $ab$ is skew and orthogonal to both. A skew vector orthogonal to these three would anticommute with $a,b,ab$, yet commute with $ab$, forcing it to vanish. Thus $D$ is $\Q$, an imaginary quadratic field, or the quaternion algebra generated by $a,b$ with negative squares and canonical conjugation. In the last case $V$ is a left module over a quaternion division algebra, so $g$ is even.

The pairing on $U$ in the hypothesis gives a nonzero invariant functional. Complete reducibility gives a fixed line. The whole fixed space in degree $2i$ is $\Q\theta^i$ by Milne. We describe the remaining representations. On the algebraic subspace $U$ the Hodge circle acts trivially, so its normal closure in $H$ acts trivially.

For $D=\Q$, the group $H_\C$ is symplectic with simple Lie algebra. The circle is nonconstant, hence its normal closure contains the whole group. For an imaginary quadratic field the two eigenspaces are paired perfectly by $\psi$, which vanishes on each by the adjoint identity. Thus $V_\C=B\oplus B^*$ with $\dim B=g$ and $H_\C=\GL(B)$. For $g>1$ the circle cannot act by scalars on $B$. Indeed its rational commutant on $V$ is $D$, since a rational Hodge endomorphism in degree one gives, after dualizing and clearing denominators, a holomorphic homomorphism of projective tori, hence an algebraic one. Equivalently the rational commutant is that of $\Hdg(A)$, so commutants extend by scalars by linear equations. If the circle were central, its rational algebraic closure would be central as well and its complex commutant would contain $\End(B)$, a contradiction. The Lie algebra of the normal closure therefore contains $\mathfrak{sl}(B)$ by simplicity, using commutators with $\mathfrak{sl}(B)$. The $\mathrm{SL}(B)$-invariants in
$\bigwedge^r B\otimes\bigwedge^s B^*$ occur for $r=s$ and for $\{r,s\}=\{0,g\}$. Indeed diagonal matrices of determinant one force the two indicator vectors of a wedge monomial to differ by a constant. For $r=s$, the central scalars also act trivially. The other two possibilities give the determinant line and its inverse, exchanged by complex conjugation. Over $\Q$ they occur together. This proves the claim in the commutative cases, including $g=1$ where there is no even middle degree.

In the quaternion case the algebra over $\C$ is $M_2(\C)$ and acts on the first factor of $V_\C=E\otimes B$, with dimensions $2,g$. Conjugation is adjunction for the standard alternating form on $E$, as follows from the formula $x^*=\operatorname{tr}(x)-x$ for two by two matrices. By the adjoint identity each pairing of two copies of $E$ is a multiple of this form. Hence $\psi$ is its tensor product with a nondegenerate symmetric form on $B$. Thus $H_\C=\mathrm O(B)$. In an orthonormal basis, conjugation by the diagonal sign matrices acts on the skew elementary matrices by distinct characters $\epsilon_j\epsilon_k$ indexed by unordered pairs. A nonzero invariant Lie ideal for the full orthogonal group contains one such matrix by averaging against its character, then all of them by permutations. Applied to the normal closure of the circle, this proves that $\SO(B)$ acts trivially on $U_\C$, including when $g=4$.

Only the trivial and determinant representations remain. A determinant vector in the exterior algebra must use each of the $g$ basis labels of $B$ an odd number of times, hence exactly once since each occurs at most twice. It therefore has degree $g$. In that degree, wedging in increasing label order identifies the subspace with one of each label with $E^{\otimes g}$. Permuting labels contributes the sign and permutes tensor factors, so determinant vectors lie in $\operatorname{Sym}^g E$. Conversely pure powers correspond to the top wedge of $e\otimes B$ for $e\in E$, on which the determinant acts as required. Pure powers span this symmetric power. This recovers the representation of \cite[Proposition~4.7]{VV}: the top wedges of the two eigenspaces for an imaginary quadratic subfield are its two extreme weights. The Hodge circle lies in $H^\circ$, so $W_A$ is of type $(g/2,g/2)$. There is no determinant occurrence in degree $g+2$, giving $\theta W_A=0$.

Rational quaternion units are Zariski dense in $\GL(E)$ after complexification, since they are the rational points of the open set of invertible elements of a rational vector space. Their pullbacks preserve algebraic classes, after clearing denominators. Thus the intersection of $W_A$ with algebraic classes is zero or all by irreducibility of $\operatorname{Sym}^g E$. For instance diagonal weights separate its monomials and the two triangular unipotent subgroups connect consecutive monomials. Finally the top cohomology is trivial under $H$, and its middle pairing is perfect. The determinant is self-dual and pairs trivially with all other isotypic summands, giving the stated nondegeneracy.
\end{proof}

In dimension two the quaternion alternative cannot occur at Picard number one. Its determinant classes would be of type $(1,1)$ and hence divisor classes by the Lefschetz theorem, contradicting the sign. This also explains why a quadric surface is excluded for Picard number one.

\section{The possible Schubert multiplicities}
Here we isolate the small list to which the graph construction must apply. The following calculation is purely about flag varieties. For every $G/P$, including those not satisfying the hypotheses below, the cellular argument at the start of the proof gives the Tate decomposition.

\begin{lem}\label{flags}
Suppose $X=G/P$ has positive dimension $d$, $b_1(X)=1$, and $b_i(X)=1$ whenever $2i<d$. If any $b_i(X)>1$, then $d$ is even and $X$ is a smooth even quadric or $\LG(3,6)$. In each case only $b_{d/2}$ exceeds one, and it equals two.
\end{lem}
\begin{proof}
For clarity we give the diagram check. By the Bruhat decomposition \cite[\S2]{RS}, $b_i$ counts minimal right coset representatives of length $i$ in the Weyl group modulo the parabolic subgroup. The cell closures generate Chow by localization and give a homology basis by the even-dimensional cell filtration. This also holds on the square, hence the diagonal is the sum of exterior products of dual classes. In particular these varieties have split Tate motives. There is just one omitted node $s$ since $b_1=1$. Discard the other connected components of the diagram. The dimension $d$ is the difference of the positive root counts of the diagram and the diagram with $s$ deleted.

Read a path starting at $s$ as a word from right to left. A simple path gives a reduced expression with only one possible right descent, $s$. Indeed there is neither an adjacent cancellation nor an available braid move, including a commutation, so the word property \cite[Theorem~3.3.1]{BB} gives reducedness and uniqueness. It is a minimal representative by the descent criterion. Two different such words of length $r$ force $b_r\ge2$. We also use words that turn back once across a double edge: the alternating string of length three there has no braid move, since the braid length is four.

If the omitted node is internal, two neighbors give $r=2$. In type $A_n$ at node $k$ the dimension is $k(n+1-k)$, leaving only $\operatorname{Gr}(2,4)=Q^4$ when $d\le4$. For $B_n,C_n$ at $2\le k<n$ the dimension is $k(4n-3k+1)/2\ge7$. In type $D_n$ at $2\le k\le n-2$ it is $k(4n-3k-1)/2\ge9$. These formulas follow by deleting the node, using positive root counts $n(n+1)/2,n^2,n^2,n(n-1)$ respectively. In each range the quadratic is concave, so the endpoints suffice for the lower bounds.

For the exceptional types other than $G_2$ the dimension is always greater than four. Here are the counts, using the root tables in \cite[Ch.~VI, plates V--VIII]{Bourbaki}. The third row gives the largest possible positive root count after one deletion.
\[
\begin{array}{l|rrrr}
 & F_4&E_6&E_7&E_8\\ \hline
\text{positive roots}&24&36&63&120\\
\text{largest deletion}&9&20&36&63\\
\text{minimum }d&15&16&27&57
\end{array}
\]
For an end of an $E$ diagram the path to the fork has at most four edges; continuing in either direction gives a repeated length at most six, strictly below $d/2$. In $F_4$ number the nodes $1,2,3,4$ starting at the given end. The paths $1234$ and $1232$ give $r=4<d/2$. For $G_2$ the dihedral group has one minimal representative of each length zero through five, by the alternating words ending at the omitted node.

The ends of $A_n$ give projective spaces. In $B_n,C_n$ the first node gives an odd quadric or projective space. Both have one cell per degree, as also follows by counting $2n$ representatives and using $d=2n-1$ and the nonzero hyperplane powers. For the other end the dimension is $n(n+1)/2$. At $n=2$ there are four cells in dimension three. For $n\ge3$ the paths $n,n-1,n-2$ and $n,n-1,n$ force a repetition at three. Only $n=3$ survives, giving $\LG(3,6)$ and the maximal orthogonal Grassmannian in seven variables. Both have eight cells by the signed permutation description of the Weyl group, with quotient order $2^3$. Since the total dimension is six, the repeated middle term accounts for the sole extra cell.

In $D_n$ the vector end gives the quadric of dimension $2n-2$. Its quotient order is $2n$, and symmetry forces the extra cell to be in the middle. At the two spinor ends $d=n(n-1)/2$, and the fork gives a repetition at three, leaving only $D_4$. These two spaces are $Q^6$ by triality \cite[\S2.1]{Kuz}. The maximal orthogonal Grassmannian in seven variables above is the same space. Intersect a maximal isotropic four-space in eight variables with a fixed nondegenerate hyperplane. Its intersection has dimension three. Conversely an isotropic three-space has two maximal extensions, one per component, given by the two isotropic lines in its two-dimensional orthogonal quotient. The intersection map on one component is a proper bijection, hence finite birational in characteristic zero, and the target is smooth. This completes the list.
\end{proof}

\section{Building graph columns}
A rational map need not preserve products of cycles. We compute its graph directly. This permits two independent middle parameters even when the source has a single numerical divisor direction.

\begin{lem}[Incidence formula]\label{incidence}
Let $\pi:B\to A$ be a projective birational morphism with $B$ integral. Let $Y=\prod_{j=1}^k\PP^{m_j}$, $\sum m_j=d\le g$, and let $\phi:Y\dashrightarrow X$ be a dominant rational map to a smooth projective $d$-fold. Choose generated line bundles on $B$ with first Chern classes $D_j$ whose sections separate first jets at a common smooth point in the isomorphism locus. If $x_j$ are the hyperplane classes on $Y$, there is a dominant rational map $f:A\dashrightarrow X$ satisfying
\[
 \phi^*\alpha=\sum_{0\le a_j\le m_j}c_a\prod_j x_j^{a_j}
 \quad\Longrightarrow\quad
 f^*\alpha=\pi_*\left(\sum_a c_a\prod_j D_j^{a_j}\cap[B]\right)
\]
for every $\alpha\in\CH^*(X)$, using graph pullback on both sides.
\end{lem}
\begin{proof}
Let $T$ be the graph closure of $\phi$ and pull the tautological quotient bundles $Q_j$ to it. On $B\times T$ impose the condition that $m_j+1$ general sections of the $j$th line bundle define a vector in the tautological line. This is a section of a direct sum of bundles of ranks $m_j$, with $j$th summand the exterior tensor product of that line bundle and $Q_j$. The universal incidence over the parameters is a vector bundle over $B\times T$ because evaluation onto these quotients is surjective. Its dimension is the parameter dimension plus $g$. Over the complement of the graph open of $T$ or the isomorphism open in $B$ the dimension drops by at least one. Requiring any entire evaluated vector to be zero also imposes one extra independent condition. The fiber dimension theorem gives dimension at most $g-1$ for these bad loci at general parameters. The chosen maps to $Y$ can be made dominant by prescribing a surjective differential at the indicated point in a fixed affine chart. This is a nonempty open condition on the sections.

Every component of the zero scheme has dimension at least $g$ by the number of equations. On the remaining open the lines are unique and elimination identifies the scheme with an open of $B$. Thus its only component has generic multiplicity one and pushes to the graph of the composite with multiplicity one. The top Chern formula \cite[\S14.1]{Fulton} gives its fundamental cycle, since the localized class is supported on this scheme and has multiplicity one on the smooth graph open. The class to integrate is therefore
\[
 \prod_j\left(\sum_{a=0}^{m_j} D_j^a x_j^{m_j-a}\right)
 \cap[B\times T].
\]
Here $c_i(Q_j)=x_j^i$ by the tautological exact sequence. Multiplying by $\alpha$ from $X$ and integrating over $T$ extracts the indicated coefficients by projective-space duality. The final pushforward gives the formula.
\end{proof}

We now produce the parametrizations needed when two middle classes must be separated. Denote the two hyperplanes on $Y=\PP^p\times\PP^p$ by $x,y$. For a middle class $\alpha$ on $X$ put
\[
 P_\alpha(x,y)=\phi^*\alpha=\sum_{a=0}^p c_a(\alpha)x^a y^{p-a}.
\]
The coefficients $c_p,c_0$ are evaluated on general horizontal and vertical fibers respectively.

\begin{lem}\label{blocks}
For either target of Theorem~\ref{B} there is a birational parametrization $\phi:Y\dashrightarrow X$ for which $c_p,c_0$ are independent on $\CH^p(X)$.
\end{lem}
\begin{proof}
On the affine chart of a quadric with coordinates $[s:u:v:w]$ and equation $sw+u\cdot v=0$, use
\[
 (a,b)\longmapsto [1:a:b+a:-a\cdot(b+a)] .
\]
For fixed $a$ this gives a dense open of a linear $p$-plane. For fixed $b$ the closure is cut out by $v=u+sb$ and is a smooth $p$-quadric, of class $h^p$ for the hyperplane class $h$. These cycles are independent. Pairing with $h^p$ gives degrees one and two. If the plane class were $h^p/2$, its integral self-intersection would be $1/2$. For a general parameter the graph over the fiber pushes to the stated closure. Indeed the omitted boundary of the full graph has dimension at most $2p-1$ and meets a general such fiber in dimension at most $p-1$, so it contributes no component to the fiber cycle.

For the Lagrangian Grassmannian use a symplectic splitting $\C^3\oplus(\C^3)^*$ and take the graph of the symmetric matrix
\[
 T(a,b)=\begin{pmatrix}a_1&a_2&a_3\\a_2&b_1&b_2\\a_3&b_2&b_3\end{pmatrix}.
\]
This is its big cell. With $a$ fixed all these Lagrangians contain the vector $(e_1,a)$, and their closure equals the locus of Lagrangians containing it, of dimension three by symplectic reduction. Let $\Sigma_w$ denote the corresponding locus for a general nonzero vector $w$. Its class is independent of $w$ since the group is connected and the cycle class map is injective on this cellular variety. Two general vectors have nonzero symplectic product, so the vertical closure misses $\Sigma_w$. With $b$ fixed and $w=(u,v)$ satisfying $u_1\ne0$, the equation $T(a,b)u=v$ determines $a$ uniquely. Its coefficient determinant is $u_1^3$ and the intersection is transverse in the symmetric-matrix chart. For a general $w$ the boundary contributes nothing. Each boundary Lagrangian contains a projective plane of directions $[w]$, and the boundary dimension is at most two, giving a union of dimension at most four in $\PP^5$. The horizontal intersection therefore has degree one. The vertical closure pairs positively with the cube of an ample divisor. These two tests give independence. The same boundary dimension argument for fibers of the graph as for the quadric applies here.
\end{proof}

For the next construction we use a symmetric very ample divisor $\theta$ as fixed above. Write $\widehat z$ for the distinguished lift of an algebraic Betti class $z$, obtained by passing to numerical classes and applying O'Sullivan's theorem. Numerical and Betti equivalence agree for abelian varieties over $\C$ by Lieberman \cite{Lieberman}. These lifts respect products and exterior products. In particular $\widehat\theta=\theta$, since a symmetric homologically trivial rational divisor vanishes.

\begin{prop}[Realizing the plane]\label{make}
For the two targets in Theorem~\ref{B}, let $z\in\Alg^p(A)$ be independent of $\theta^p$. A dominant rational map $f$ exists with a split transpose graph whose middle columns span $\Q\theta^p+\Q\widehat z$ in Chow. If $z$ is a divisor polynomial in cohomology or if $\rho=1$, $D$ is noncommutative, $g=2p$ and $z\in W_A$, the graph admits a Lefschetz splitting.
\end{prop}
\begin{proof}
We use only the leading case of the Segre prescription \cite[Lemma~16.2]{previous}, recalled here to make the Chow realization explicit. On the blowup $\pi:B\to A$ of the resulting ideal with exceptional Cartier divisor $F$, write $b_j=(-1)^{j-1}\pi_*(F^j\cap[B])$ for $j>0$. Then
\[
  b_j=0\ (j<p),\qquad b_p=N\widehat z+c\theta^p,\qquad N>0.
\]
To obtain the ideal, clear denominators in $\widehat z$. For each integral codimension-$p$ component $Z$ occurring with negative coefficient, intersect $p$ general members of $|k\theta|$ through $Z$ for $k$ large. Its twisted ideal is then globally generated. Each cut can avoid the generic points of all preceding components outside $Z$, and the sections can simultaneously be chosen to give a basis of the conormal space at the generic point of $Z$. This uses the infinitude of $\C$ and the fact that the local ring there is regular of dimension $p$. The resulting proper intersection is $[Z]+R$ with $R$ effective, because the local intersection length at that point is one. Replacing $-[Z]$ by $R-k^p\theta^p$ gives an effective representative for $N\widehat z+c\theta^p$. At a component of multiplicity $e$, take the subscheme defined generically by $(u_1^e,u_2,\dots,u_p)$ in regular parameters. Take its scheme-theoretic closure from a dense open where this is a regular embedding, and take the union over the components. The resulting closed subscheme has precisely the prescribed top cycle. For its blowup the lower pushforwards vanish by dimension. Over the regular-embedding open the exceptional divisor is the projective normal bundle, with normal line $\mathcal O(-1)$. Integrating its $(p-1)$st hyperplane power gives one over the base scheme, with multiplicity $e$ in its fundamental cycle. This proves the displayed sign and formula for $b_p$ by localization, since the excluded subset in the center has codimension greater than $p$ in $A$.

No higher $b_j$ will be needed, since the exponent of $x$ is at most $p$. Take $D_1=t\pi^*\theta-F$ and $D_2=m\pi^*\theta$, with $t$ sufficiently large and $m$ positive. The first is very ample by relative very ampleness of the tautological bundle of the blowup, and the second separates first jets off the center. Lemma~\ref{incidence} gives
\[
 f^*\alpha=P_\alpha(t,m)\theta^p-c_p(\alpha)b_p
                     \quad(\alpha\in\CH^p(X)).
\]
In the basis $\theta^p,\widehat z$, the two coordinate functionals are $P_{(-)}(t,m)-c\,c_p$ and $-N c_p$. Their wedge has leading coefficient in $m$ equal to $-N c_0\wedge c_p$ at degree $p$. This is nonzero by Lemma~\ref{blocks}. Choose $m$ avoiding the finitely many roots. In every other degree $i$ a generator may be taken to be an ample power. Its graph pullback is a linear combination of $\theta^i$ and, only for $i>p$, $\theta^{i-p}\widehat z$. It is numerically nonzero. Indeed a general intersection of $i$ very ample divisors meets the open over which the map is smooth on a dense open of its domain. Pulling it to the graph gives an effective cycle with a component meeting that domain in dimension $g-i$. Pushing to $A$ and intersecting with $\theta^{g-i}$ gives positive degree.

These independent numerical columns have complementary dual rows by the definition of numerical equivalence. Lifting the rows to Chow leaves the pairings unchanged. Since the Chow motive of the target is a sum of Tate motives, these rows define a retraction. In the divisor case all columns are polynomials in symmetric divisors. The perfect Poincar\'e pairing remains perfect on $H$-invariants by complete reducibility, so dual rows can likewise be chosen in symmetric divisors.

In the sign case $\theta\widehat z=0$ by Lemma~\ref{groups} and the distinguished section. Every other column is a multiple of $\theta^i$. After changing the middle basis to $\theta^p,\widehat z$, take the usual dual powers of $\theta$, normalized by $\deg\theta^g$, and an extra row $\widehat w$ with $w\in W_A$ and $\int_A wz=1$. Such an algebraic class exists by the lemma. Its pairing with $\theta^p$ vanishes. The extra projector term is $\widehat w\times\widehat z$. Its class is $H$-invariant since the two signs cancel, hence is a divisor polynomial by Milne on $A^2$. Both the term and the same polynomial in symmetric divisors are distinguished and numerically equal, hence equal in Chow. This proves the required membership.
\end{proof}

\section{Proofs of the graph criteria}\label{finish}
We combine the two independent conditions. Betti multiplicities restrict the target. The incidence formula then enforces the graph condition in Chow.

\begin{proof}[Proof of Theorem~\ref{B}]
A splitting forces two independent algebraic middle columns because the target is cellular. The converse and the plane assertion follow from Proposition~\ref{make}. If $\rho\ge2$, choose a divisor independent of $\theta$ and multiply by $\theta^{p-1}$. Independence persists since further multiplication by $\theta^{g-p-1}$ gives the hard Lefschetz isomorphism on degree two. Thus Proposition~\ref{make} gives a Lefschetz splitting. The same proposition proves sufficiency of the quaternionic condition when $g=2p$.

Suppose now $\rho=1$ and a Lefschetz splitting exists. Its cohomological image in degree $2p$ is an $H$-stable plane since the projector is a divisor polynomial. It contains the graph pullback of an ample power, whose positive pairing was justified in Proposition~\ref{make}. Lemma~\ref{groups} forces $g=2p$. Its complementary line cannot occur for commutative $D$ because it has dimension one. Thus the line is an algebraic determinant line, exactly as required in \eqref{quat}. This proves Theorem~\ref{B}.
\end{proof}

The exceptional Lagrangian Grassmannian has the same list of even Betti numbers as a six-dimensional quadric. Lemma~\ref{blocks} is the step ensuring that this numerical coincidence also gives the same answer for graphs.

\begin{proof}[Proof of Theorem~\ref{A}]
In each degree the graph image is an $H$-stable subspace of algebraic classes of dimension $b_i(X)$ containing a class of positive pairing, as above. Thus $b_1(X)=1$ by the Picard number. Lemma~\ref{groups} gives $b_i(X)=1$ except possibly when $2i=g$. Poincar\'e duality would reflect a repeated term at $i=g/2$ to another at $d-i$, so any repetition requires $d=g$. Lemma~\ref{flags} leaves precisely the two targets of Theorem~\ref{B}, which now gives the asserted equivalence. The middle image follows from Lemma~\ref{groups} and Proposition~\ref{make}.

When all multiplicities are one, the big cell gives a birational map $\PP^d\dashrightarrow X$. Apply Lemma~\ref{incidence} with one factor and the bundle of class $\theta$ on $A$. The images of ample powers are nonzero multiples of $\theta^i$ by positivity. The complementary powers yield dual rows and a Lefschetz splitting, proving Theorem~\ref{A}.
\end{proof}

The last construction applies without a homogeneity assumption to any smooth projective unirational $d$-fold with Chow motive $\bigoplus_{i=0}^d\Q(-i)$. A dominant parametrization by projective space of higher dimension restricts to a dominant one on a suitable linear $d$-plane, by choosing its tangent space complementary to the kernel of the differential at a smooth point of the parametrization.

\section{Transfer on all powers}\label{powers}
There is a useful way to apply a sign class without constructing any new primitive cycle. A second sign makes the external product visible to the full group.

\begin{proof}[Proof of Theorem~\ref{C}]
A graph as in (1) gives (2) by Theorem~\ref{B} and the nonzero sign line of Lemma~\ref{groups}. Assume (2). Write the given class on $A^m$ as $u=u_++u_-$ according to the two characters of $H/H^\circ$. The decomposition on connected invariants is rational since the component group has order two. The invariant part $u_+$ is algebraic by Milne, hence the nonzero sign part $u_-$ is algebraic as well. By Lieberman, for a suitable algebraic class $v$ of complementary degree we have $\int_{A^m}vu_-=1$. No sign condition on $v$ is necessary.

Take any rational connected invariant $x$ on $A^n$ with its analogous decomposition. The product $u_-\times x_-$ is $H$-invariant and hence is a rational polynomial in classes of divisors on $A^{m+n}$. For the projections $p_1,p_2$ to the two blocks, we have
\[
 x_-=(p_2)_*\bigl(p_1^*v\smile (u_-\times x_-)\bigr).
\]
The right side is algebraic. The invariant part $x_+$ is already algebraic by Milne. This proves (3). Conversely (3) gives algebraicity of $W_A$ by taking $n=1$, hence (1) by Theorem~\ref{B}. Finally the Hodge classes on a power are the invariants of the diagonal Hodge group: fixing the Hodge circle is precisely the equality of the two Hodge indices, and a rational vector has rational stabilizer. When this group is $H^\circ$ we obtain the last assertion of Theorem~\ref{C}.
\end{proof}

In particular, failure of the graph test in this quaternionic setting would imply equality of the algebraic connected invariants with the divisor algebra in cohomology on every power. With the maximal connected Hodge group it would give nonalgebraic rational Hodge classes already on one copy. This implication does not supply an example of such failure.

\subsection{A family with a nontrivial sign}
The quaternionic Pryms of unramified quaternion-group covers of a genus-three curve provide an example. Van Geemen and Verra \cite[\S3, Corollary~4.10 and \S6]{VV} show that these eightfolds fill a six-dimensional family of quaternion type, that the general complex Hodge group is $\SO_8$ in its two standard copies, and that their quaternionic classes are algebraic, the latter using Schoen's construction \cite{Schoen}. Take a very general member. Its endomorphism algebra is exactly the given quaternion algebra: over $\C$ the commutant of the two standard copies is $M_2(\C)$ and the given algebra already has dimension four. The polarization has quaternion conjugation as adjoint, giving Picard number one. Thus every rational line in the nine-dimensional quaternionic space occurs beside $\theta^4$ for a map to $Q^8$ with a Lefschetz splitting. The sign column in an adapted basis lies outside the divisor algebra, although the projector belongs to it.

One can see the failure directly on the two families of maximal projective spaces on the quadric. In fact, for any source satisfying \eqref{quat}, take the graph of Proposition~\ref{make} with $g=2p$, $X=Q^{2p}$ and a nonzero sign class $z$. For any maximal linear space $M\simeq\PP^p$ in either ruling, the horizontal coefficient of $[M]$ in Lemma~\ref{blocks} is
\[
 c_p([M])=\int_{Q^{2p}}[M]h^p=1 .
\]
The equality uses the linear-section class of the horizontal fiber. Hence for the actual transpose graph one has
\[
 f^*[M]\equiv-N\widehat z\pmod{\Q\theta^p},\qquad
 f^*h^p\equiv-2N\widehat z\pmod{\Q\theta^p}.
\]
The second calculation uses $\int_{Q^{2p}} h^{2p}=2$. Each of these is outside the divisor algebra even in cohomology, including the pullback of the hyperplane power itself. Yet $f^*h$ is a divisor and $(f^*h)^p$ is a divisor product. Thus a Lefschetz splitting need not preserve divisor generation under the graph pullback, or make that pullback multiplicative. The distinction relies on allowing a rational map with indeterminacy. For a morphism, the pullback of a hyperplane power is always the corresponding power of the pullback.

For the eight-dimensional Prym source the target $Q^6$ is excluded by Theorem~\ref{A}. More generally if $\rho=1$ and $\dim\Alg^p(A)>1$ with $2p<g$, the target $Q^{2p}$ admits split graphs and none has a Lefschetz splitting. The target $\LG(3,6)$ has the same distinction at $p=3$.

\section{Prescribed columns and rows by translation}\label{translate}
We now work with a fixed Tate inclusion. The distinguished section
of O'Sullivan \cite[Theorem~6.2.5 and Corollary~6.2.6]{OS}, together
with Lieberman's theorem \cite{Lieberman}, gives the hats used in
Theorem~\ref{D}. It commutes with products and the operations of
abelian homomorphisms. In particular an action by a correspondence
which is a polynomial in symmetric divisors takes distinguished
classes to distinguished classes. We first show why translation only
on the output suffices for arbitrary divisor correspondences.

\begin{lem}[Action on a family of columns]\label{act}
Let $\phi:U\to H^{2i}(A,\Q)$ be an equivariant linear map with
algebraic image. For $Z\in\mathsf L^g(A\times A)$ the map
$u\mapsto Z_*\widehat{\phi(u)}$ belongs to $\mathcal T_i(U)$.
\end{lem}
\begin{proof}
Call the two factors source and target and denote their projections
by $p_1,p_2$. Every divisor is a sum of pullbacks and a normalized
mixed divisor $M$, trivial on the two axes. The latter corresponds
to a homomorphism $A\to A^\vee$ from the target by the universal
property of the Poincar\'e bundle \cite[\S\S9--10]{AV}. It is
symmetric under simultaneous inversion. Indeed the bundle is
additive in both variables. On the source split each divisor
into a symmetric part and an element of $\operatorname{Pic}^0_\Q$
by taking half the sum and half the difference under inversion.

By expansion and polarization it suffices to treat terms
\[
 p_1^*d_1\,p_2^*d_2\,(M+p_1^*L)^m,\qquad
 L\in\operatorname{Pic}^0(A)_\Q ,
\]
with $d_1$ a polynomial in symmetric divisors and $d_2$ any
divisor polynomial, of codimensions adding to $g-m$. In fact
a product of $m$ elements of a rational vector space inside a
commutative ring is a rational linear combination of $m$th powers
of sums, by inclusion-exclusion and division by $m!$. Clear
denominators inside the power. We can suppose the homomorphism
for $M$ is an isogeny. To see this, add an integer multiple of
a fixed mixed divisor corresponding to a polarization. The
determinant on first homology is a polynomial with nonzero leading
coefficient. Interpolating the $m$th power at $m+1$ integers
avoiding its roots recovers the original expression.

Choose $a$ mapping to $L$ under the isogeny. Additivity gives
$M+p_1^*L=(1\times t_a)^*M$. The action of the displayed term is
therefore
\[
 d_2\cdot t_a^*
 (p_2)_*\big(p_1^*(d_1\cdot\widehat{\phi(u)})\,M^m\big).
\]
This uses the projection formula and base change by an isomorphism.
Inside the translation is a distinguished lift, and its Betti map is
equivariant by Milne's theorem and Poincar\'e duality. Its codimension
is $i-\operatorname{codim}d_2$, with negative degrees giving zero.
The expression is of the required form.
\end{proof}

There is a converse at the level of paired families. It is important
that the same equivariant map be used on a full family of columns.

\begin{lem}[Paired families]\label{paired}
If $c\in\mathcal T_i(U)$ and $r\in\mathcal T_{g-i}(U^\vee)$ then
for dual bases $u_j,u_j^\vee$ the class
\[
                 \sum_j r(u_j^\vee)\times c(u_j)
\]
belongs to $\mathsf L^g(A\times A)$.
\end{lem}
\begin{proof}
By bilinearity consider one generator on each side. Before the two
translations and divisor multiplications we have the distinguished
lift of the image of the canonical element of $U^\vee\otimes U$
under two equivariant maps. Its Betti class is invariant, so Milne
expresses it as a divisor polynomial. Taking symmetric representatives
gives the same distinguished lift in Chow. Independently translating
the two factors preserves divisor polynomials, as does multiplying
by the two remaining divisor factors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D}]
Suppose the prescribed projector $P$ belongs to $\mathsf L^g$.
Its Betti action commutes with $H$, so $U_i$ is stable. The
cohomological row map $U_i^\vee\to H^{2g-2i}(A,\Q)$ is equivariant:
it is the dual of the projection onto $U_i$ with codomain restricted
to that space, under Poincar\'e duality. It has algebraic image.
Apply $P$ to the distinguished lifts of the Betti columns.
This gives the actual columns in Chow because the rows pair with
the lifts by the same degrees as with the original columns.
Equivalently the matrix on equal Tate twists is the identity and
there are no maps between distinct twists over a point.
Applying the transpose to the lifted rows likewise recovers the
actual rows. Lemma~\ref{act} gives both necessary conditions.
Conversely Lemma~\ref{paired}, summed over $i$, gives the specified
projector as a divisor polynomial.

For existence alone take an equivariant projection to $U_i$ by
reductivity of $H$. To see that its dual rows are algebraic,
extend it by zero on other cohomological degrees. Its representing
class is an invariant on $A^2$, hence algebraic by Milne.
Take any original algebraic dual rows supplied by the split
inclusion and act on them by the transpose of this projection.
They now represent its dual rows. Their distinguished lifts belong
to $\mathcal T_{g-i}(U_i^\vee)$ by definition, and still pair dually
with the actual columns. They give a retraction in Chow. The
specified-projector assertion finishes the proof.
\end{proof}

\begin{cor}[The quaternionic column test]\label{qcol}
Suppose $\rho=1$ and $D$ is noncommutative. After testing stability
of the Betti image, choose bases respecting its trivial and determinant
summands. For a Lefschetz retraction to exist it is necessary and
sufficient that each trivial column be a divisor polynomial and
that every determinant column lie in
\[
 \operatorname{span}_\Q\{t_a^*\widehat w:
   a\in A(\C),\ w\in W_A\cap\Alg^{g/2}(A)\}.
\]
A specified retraction gives a Lefschetz projector exactly when its
dual rows also satisfy the respective tests.
\end{cor}
\begin{proof}
Apply Lemma~\ref{groups} to $U_i+\Q\theta^i$, whether or not
$U_i$ itself pairs positively. The only nontrivial character possible
is the determinant, occurring only in middle degree. For a trivial
line the defining space of maps gives precisely divisor polynomials
by Milne and the distinguished section, using $j=0$ for the converse.
For a determinant line one must have $i=j=g/2$ for a nonzero
generator, giving precisely the stated translates. Both characters
are self-dual and the construction is additive in the domain by
extension of each map by zero on the other summands.
\end{proof}

In particular a fixed split graph to an even quadric from a
quaternionic source of the same dimension has an exact Chow test
even when its two middle columns are not both divisor polynomials.
Deciding membership in a span of translates may still require
rational equivalences. The criterion is not a decision algorithm.

\section{Translation operators for an arbitrary projector}\label{rad}
For a summand not necessarily of Tate type we keep both copies of
$A$, but use only operators that change degree by at most one as
generators. The use of points in the divisor algebra is already
present in Kahn's Pontryagin description \cite[Theorems~1--2]{Kahn}.
Here the multiplication on correspondences is composition.
We use Beauville's weights \cite{Beauville} and give the argument
for the precise radical filtration.

Write $B=\mathsf L^g(A\times A)$, let $B_0$ be the span of
degree-$g$ products of symmetric divisors, and let $B_r$ denote
the span of products with exactly $r$ factors from
$\operatorname{Pic}^0(A\times A)_\Q$ and $g-r$ symmetric factors.
Let $N$ be the kernel of Betti realization in $B$. Write
$T_a=t_a^*$ as an endomorphism of the Chow motive. Let $\pi_i$ denote the canonical distinguished
projector onto degree $i$ of $A$, and put $P_{ji}=\pi_j P\pi_i$ for any Chow endomorphism $P$.
Indeed these projectors are polynomials in $[2]^*$ by interpolation
on the eigenvalues $2^i$ in cohomology. Graphs of homomorphisms
are distinguished and cohomological identities between distinguished
classes hold in Chow. The $\pi_i$ belong to $B_0$ by Milne.

\begin{thm}[Translation length and the radical]\label{filtration}
The algebra $B$ is generated by $B_0$ and
\[
        L_a=\log T_a=\sum_{j=1}^{g}(-1)^{j+1}(T_a-1)^j/j,
                     \qquad a\in A(\C).
\]
The $L_a$ have weight one. The Jacobson radical is $N$, and
\[
          N^r=\bigoplus_{d=r}^g B_d\quad (r\ge1),
       \qquad N^{g}\ne0,\qquad N^{g+1}=0.
\]
For any Chow endomorphism $P$, in particular any prescribed
projector, membership in $B$ is equivalent to the following
block tests.
\begin{enumerate}
\item $P_{ji}=0$ for $j>i$.
\item Each $P_{ii}$ is the distinguished lift of an $H$-equivariant
Betti endomorphism.
\item For $j<i$ the block $P_{ji}$ lies in the span of
\[
           \pi_j L_b^u\, Z\, L_a^v\pi_i,\qquad
           u,v\ge0,\quad u+v=i-j,\quad Z\in B_0,\quad a,b\in A(\C).
\]
For $i-j>g$ this span is zero.
\end{enumerate}
\end{thm}
\begin{proof}
Kahn's composition theorem \cite[Corollary~4.1]{Kahn} makes
$B$ an algebra. The diagonal is a distinguished lift of an invariant,
so is in $B_0$. Its translates give $T_a\in B$. Multiplication
by two on both factors acts by $2^{2g-r}$ on $B_r$, since pullback
on symmetric divisors multiplies by four and on algebraically
trivial ones by two. This gives a direct sum decomposition.
Equivalently conjugation by $[2]^*$ on correspondences acts by
$2^{-r}$ there. Indeed simultaneous pullback is left composition
by $[2]^*$ and right composition by $[2]_*$, and
$[2]_*=2^{2g}([2]^*)^{-1}$ by the degree formula and the
distinguished graph identities. Hence $B_r B_s\subset B_{r+s}$,
with higher weights zero, and only blocks $i-j=r$ can occur.

Positive weights act trivially on cohomology. The algebra $B_0$
realizes isomorphically as the product of the commutants of $H$
on each Betti degree, by Milne and distinguished injectivity.
It is semisimple since $H$ is reductive. Thus the positive part
is $N$, nilpotent of index at most $g+1$, and equals the Jacobson
radical. Since $T_a-1$ belongs to it, the logarithm and exponential
identities are finite. The relation $t_{2a}[2]=[2]t_a$ of maps
gives
\[
       ([2]^*)^{-1} T_a [2]^*=T_{2a}=T_a^2 .
\]
Taking logarithms shows $L_a\in B_1$.

We next prove that $B$ is spanned by $T_b Z T_a$ with $Z\in B_0$.
By polarization it suffices to consider the $g$th power of a divisor
on $A^2$. After clearing denominators, write it as the sum of a
symmetric divisor and an algebraically trivial one. Interpolation
after adding multiples of a fixed symmetric ample divisor reduces
to the case of ample symmetric part. Its polarization is surjective
on complex points, so the sum is a translate of the symmetric
part. Translating a correspondence independently on the two
factors is composition on the left and right by translations,
with a change of sign on the source point. This proves the span.
Expanding both exponentials and comparing weights gives
\[
      B_d=\operatorname{span}_{\Q}
        \{L_b^u Z L_a^v:\ u+v=d,\ Z\in B_0,\ a,b\in A(\C)\}.
\]
Inclusion in $N^d$ follows, giving the reverse containment needed
for the power formula. Taking blocks proves necessity of the
tests. Each permitted block belongs to $B$ by construction,
which proves sufficiency.

For sharpness we include the differential-form argument of
Mumford and Bloch--Srinivas \cite{Mumford,BS} in this setting.
If $(T_a-1)^g$ were zero for every $a$, application to the origin
cycle would give
\[
       \sum_{j=0}^g(-1)^{g-j}\binom gj[-ja]=0
                    \quad\text{in }\CH^g(A)
\]
for every complex point, where brackets here mean point classes.
On $A\times A$ take the corresponding sum of graphs of
multiplication by $-j$, with parameter in the first factor.
The relation holds on its generic fibre with rational coefficients.
Indeed choose a countable algebraically closed field of definition
inside $\C$ and embed the parameter function field into $\C$
over it. The resulting complex point satisfies the relation.
Its rational equivalence is defined over a finitely generated
extension of the function field. Spreading the finitely many cycles
and relations over a smooth open model and specializing at a closed
point gives the relation over a finite extension. Pushing down and
dividing by the degree gives it over the function field. Equivalently,
one uses injectivity of rational Chow groups under field extension,
via flat pullback to the open and refined pullback to that point.

Localization now represents the sum by a cycle supported over a
proper closed subset of the parameter space, also after return to
$\C$. Such a correspondence acting from the second factor to
the first annihilates holomorphic top forms. Resolve each supporting cycle itself and integrate a pulled-back
top form against the pullback of a conjugate top form on the
parameter. The latter pullback vanishes because the projection
has rank less than $g$ on a dense open. Nondegeneracy of the
top-form pairing gives the assertion directly.
But the graph sum acts by
$\sum_j(-1)^{g-j}\binom gj(-j)^g=(-1)^g g!$ on nonzero top
forms, by the finite difference of a degree-$g$ polynomial.
This contradiction proves sharpness.
\end{proof}

For a fixed diagonal idempotent $e\in B_0$ all idempotents in $B$
lifting it are obtained by conjugation by $1+N$. Indeed for such
a lift $p$ the element $w=pe+(1-p)(1-e)$ satisfies $we=pw$
and $w-1\in N$. Its inverse is the geometric sum through degree
$g$. Conversely every such conjugate has the indicated diagonal.
This is the usual idempotent lifting calculation. The power formula
specifies the length of the correction and the allowed blocks in the divisor algebra.

\begin{cor}[Ground fields]\label{ground}
Let $A$ be an abelian variety over any field $k$. Use the algebra
$B(k)$ generated in codimension $g$ by ordinary products of
$k$-divisors on $A^2$, with rational coefficients and composition.
Take $B_r(k)$ with the same convention. The block tests of
Theorem~\ref{filtration} remain necessary and sufficient over $k$,
using $a,b\in A(k)$, $Z\in B_0(k)$ and replacing the diagonal
test by $P_{ii}\in\pi_i B_0(k)\pi_i$. Moreover
\[
        \operatorname{rad}(B(k))^r=\bigoplus_{d=r}^g B_d(k)
                         \qquad(r\ge1).
\]
If $A(k)$ is torsion then the radical vanishes.
\end{cor}
\begin{proof}
We spell out the two field issues. First Kahn's
\cite[Lemma~2.4 and Corollary~4.1]{Kahn} gives the multiplication
projectors and graphs of homomorphisms in the divisor algebra
and numerical injectivity for symmetric products. The Chow--K\"unneth projectors are in the divisor
algebra, and conjugation by $[2]^*$ fixes them. The conjugation
calculation uses the multiplication eigenvalues $2^i$ on the
Chow motive and the finite flat degree $2^{2g}$, also in
characteristic two. They therefore belong to $B_0(k)$.

For semisimplicity of $B_0(k)$ use the invariant calculation in
the proof of \cite[Lemma~14.1]{previous} on $A^2$. With
$\ell$ invertible in $k$, after extending scalars to
$\overline{\Q}_\ell$ the symmetric divisor algebra of correspondences
realizes as the product of the degreewise commutants of the
centralizer of $\operatorname{End}_k^0(A)$ in the symplectic group
of first cohomology. The cited calculation uses a $k$-polarization,
pair contractions on the multiplicity spaces and the perfect
pairing on invariants. In particular its rational intersection
matrices preserve their ranks under scalar extension, and the
centralizer is reductive. Hence the realized algebra is semisimple,
and so is $B_0(k)$. No descent of a sum of geometric divisor
products is being assumed.

Second, to span $B(k)$ by translates, reduce as before to a
symmetric ample divisor $D_0$ on $A^2$ and an algebraically trivial
divisor $L$, both defined over $k$. There is a positive integer $n$
and a point $x\in A^2(k)$ with
$\phi_{D_0}(x)=nL$ in the dual abelian variety, by an isogeny
inverse up to multiplication defined over $k$. Thus for
$j=0,\ldots,g$ the classes $(D_0+jnL)^g$ are translates by $jx$.
Interpolating over $\Q$ gives $(D_0+L)^g$, regardless of the
characteristic. The remaining weight and logarithm arguments are
unchanged. For torsion points $T_a$ is both unipotent and of
finite order over $\Q$, hence the identity. The spanning formula
then gives $B(k)=B_0(k)$.
\end{proof}

\section{Tensor cancellation and fixed cohomological images}\label{cancel}
For this section write $R_A=\End(h(A))$, $B_A=\mathsf L^g(A^2)$, $B_{A,0}=B_0$ and $N_A=N$ as in Section~\ref{rad}. A bar denotes Betti realization. We first normalize the image of the given inclusion, independently of a choice of retraction. This brings the filtration of Theorem~\ref{filtration} into the splitting problem for arbitrary summands.

\begin{prop}[A coordinate for the image]\label{slope}
Let $j:M\to h(A)$ be split and let $U=\operatorname{im}\bar j$. Stability of $U$ under $H$ is necessary for a Lefschetz splitting. If it holds, choose any $e\in B_{A,0}$ projecting in cohomology onto $U$. For any retraction $r$ put $p=jr$ and define
\[
 a=(1-e)pe(epe)^{-1}\in (1-e)R_Ae
\]
with the inverse in $eR_Ae$. Then $\bar a=0$, the expression is independent of $r$, and a Lefschetz splitting exists precisely when $a\in (1-e)N_Ae$. If so, the projectors of all Lefschetz splittings are, without repetition,
\[
 (1+a)(e+v)(1-a),\qquad v\in eB_A(1-e).
\]
\end{prop}
\begin{proof}
The realization of a divisor projector is equivariant. Conversely, for a stable graded subspace choose an equivariant projection degree by degree by reductivity. Milne's invariant theorem and injectivity of realization on symmetric divisor products give the idempotent $e$. Since $\bar p$ and $\bar e$ act as the identity on their common image, $epe-e$ and $pep-p$ are homologically trivial. Each is nilpotent by Kimura's theorem \cite[Proposition~7.5]{Kimura} for the finite-dimensional motive of an abelian variety. Thus both corner inverses exist, by finite geometric series. It follows that $ep:(A,p)\to(A,e)$ is invertible, with right inverse $pe(epe)^{-1}$ and left inverse $(pep)^{-1}pe$.

In particular $ej:M\to(A,e)$ is invertible. In $h(A)$ the normalized inclusion $j(ej)^{-1}$ is $pe(epe)^{-1}=e+a$. This proves independence and $\bar a=0$. If a Lefschetz projector $p$ is available the finite geometric series already lies in $eB_Ae$, so $a$ lies in the indicated radical corner. Conversely, $a^2=0$, $ae=a$ and $ea=0$. Hence $1+a$ is invertible with inverse $1-a$ and carries the standard inclusion of $(A,e)$ onto the given subobject. A projector $q$ has this latter image precisely when $qj=j$ and $q=jr_q$ for some row $r_q$. In that event $r_q=rq$ is its unique corresponding retraction. Conjugating back, projectors onto the standard subobject satisfy $qe=e$ and $eq=q$ and hence are exactly $e+v$ with $v\in eR_A(1-e)$. When $a\in N_A$ the conjugation preserves $B_A$. This proves both assertions.
\end{proof}

We will use two operations that preserve the divisor algebra. First, given an endomorphism of $h(A_1)\otimes h(A_2)$, its partial trace in the second variable is obtained on cycles by identifying the two $A_2$ coordinates along their diagonal and pushing to $A_1^2$. Pullback and pushforward here are along homomorphisms, so preserve divisor products in the sense of their span by Kahn \cite[Theorem~1]{Kahn}. For decomposable endomorphisms,
\[
 \operatorname{Tr}_2(x\otimes y)=\operatorname{tr}(y)x,\qquad
 \operatorname{tr}(y)=\sum_i(-1)^i\operatorname{Tr}(\bar y|H^i(A_2,\Q)).
\]
Indeed the cycle computation gives the intersection degree with the diagonal, and the cohomological diagonal gives the alternating trace. In particular one can take a trace in a single degree by first composing with the corresponding K\"unneth projector. This avoids cancellation between even and odd degrees. The partial trace sends each weight $d$ to weight $d$ or zero. To see this, conjugate by the invertible multiplication pullbacks $[2]^*$ on both varieties. In the traced variable conjugation disappears by cyclicity of the trace, while in the other variable it commutes with taking the trace. The weight eigenspaces are those of Theorem~\ref{filtration}.

Second, the Lefschetz group of a product maps onto that of each factor. Here are details for the full groups, including components. Up to isogeny, decompose both varieties into powers of the same list of pairwise nonisogenous simple varieties, allowing multiplicity zero. The group is independent of the polarization since any two polarization forms differ by an invertible endomorphism in the algebra being centralized. Choose product polarizations in this decomposition. The projections onto the simple factors and the matrix units acting on repeated copies force a centralizing element to act diagonally by one common operator on all copies of a given simple factor. Such an operator must centralize the endomorphism algebra of that factor and preserve its form. Conversely any list of such operators works. Restriction to a subproduct simply forgets the unused simple types, proving surjectivity.

\begin{proof}[Proof of Theorem~\ref{E}]
Tensoring retractions proves sufficiency. For necessity with split inclusions write $U_i=\operatorname{im}\bar j_i$. A Lefschetz projector for the tensor product makes $U_1\otimes U_2$ stable. Contracting the second factor by all linear functionals recovers $U_1$, since $U_2\ne0$. This span is stable under the first component of every element of the product group. Surjectivity just proved gives stability under the whole group of $A_1$. The same argument applies to $U_2$.

Choose $e_i$ and $a_i$ as in Proposition~\ref{slope}. Use $e_1\otimes e_2$ for the product. Normalization commutes with this tensor product because the inverse of $(e_1j_1)\otimes(e_2j_2)$ is the tensor product of the inverses. Thus the coordinate of the product inclusion is
\[
 a_{12}=a_1\otimes e_2+e_1\otimes a_2+a_1\otimes a_2.
\]
It belongs to the divisor radical by the assumed splitting, even when the available retraction mixes the factors. Sandwich this equality between $1\otimes e_2$ on both sides. Only $a_1\otimes e_2$ survives. Choose a degree $d$ with $U_2^d\ne0$, compose with $1\otimes\pi_d$ in the second factor and trace it out. The output is
\[
                (-1)^d\dim U_2^d\,a_1\in B_{A_1}.
\]
Hence $a_1\in N_{A_1}$, and the same argument with the indices interchanged gives $a_2\in N_{A_2}$. Proposition~\ref{slope} proves the claim. For prescribed projectors $p_i=j_ir_i$, taking the single-degree trace of $p_1\otimes p_2$ directly recovers the same nonzero multiple of $p_1$, and likewise for $p_2$.

Finally suppose the sources are motives of nonempty smooth projective varieties and only the product is known to split. Choose $u:\one\to h(X_2)$ and $v:h(X_2)\to\one$ with $vu=1$, using the structure morphism and a complex point. If $r$ retracts the tensor inclusion, then
\[
       (1\otimes v)r(1\otimes j_2u)
\]
retracts $j_1$. Interchanging the factors proves splitness of $j_2$. Both Betti images are now nonzero since each contains a copy of the unit. This reduces to the split case.
\end{proof}

\begin{cor}[Order of the displacement]\label{order}
With the above choices and assuming Lefschetz splittings, set $\nu(a)=\sup\{r\ge1:a\in N_A^r\}$, with $\nu(0)=\infty$. Then
\[
                \nu(a_{12})=\min(\nu(a_1),\nu(a_2)).
\]
In particular the order persists under every positive tensor power using the same projection on each copy.
\end{cor}
\begin{proof}
Exterior products add weights, by the definition using symmetric and algebraically trivial divisors. Thus the three-term formula gives the lower bound. The two sandwiches, compositions with degree projectors and traces preserve the filtration by the weight calculation above. Applying them to $a_{12}$ gives the reverse bound. The conclusion includes the case of zero displacement.
\end{proof}

The order is taken relative to the chosen cohomological projections. The existence assertion is independent of these choices. A geometric application shows why a test of the actual Chow inclusion is needed even when the entire Betti map is fixed.

\begin{prop}[Graphs in one Betti fibre]\label{fiber}
Let $2\le c<g$ and $\alpha\in\CH^c(A)$ be homologically trivial. There exist dominant rational maps $f_0,f_1:A\dashrightarrow\PP^c$ with the same Betti pullback in all degrees and split transpose graphs. The first admits a Lefschetz splitting. The second admits one exactly when $\alpha\in\mathsf L^c(A)$. These conclusions persist for $f_i\times\operatorname{id}_F$ for every complex abelian variety $F$.
\end{prop}
\begin{proof}
We use the realization of effective centres in \cite[Lemmas~3.5--3.6]{previous}, including the projection immediately following Lemma~3.6. For a symmetric very ample class $L$ they give a reduced pure codimension-$c$ centre of class $n\alpha+bL^c$ with $n>0$. We may increase $b$ by adjoining general complete intersections of $c$ divisors in $|L|$, avoiding common components. Take $b>0$ and also construct a centre of class $bL^c$ using only such intersections. Call the latter $Z_0$ and the former $Z_1$.

For one integer $t$ sufficiently large for both centres, the blowup construction followed by general projection yields maps $f_i$ satisfying, for the hyperplane class $l$,
\[
 f_i^*l^j=(tL)^j\quad(0\le j<c),\qquad
 f_i^*l^c=(tL)^c-[Z_i].
\]
Indeed on the blowup the linear system has class $tL$ pulled back minus the exceptional divisor. The exceptional powers below $c$ push to zero and its $c$th power pushes to $(-1)^{c-1}[Z_i]$. General projection has indeterminacy in codimension $c+1$ there, so localization preserves these columns. We take $t^c>b$. The resulting columns have identical nonzero Betti classes, and pairing with the complementary powers of $L$ and dividing by the resulting degrees gives Chow retractions in the Tate decomposition of $h(\PP^c)$.

If the columns are divisor products, the indicated rows give a Lefschetz projector. Conversely, any such projector fixes the top column $w=f_1^*l^c$ and has image on codimension-$c$ cycles exactly $\Q w$. It must send $L^c$ to $w/(t^c-b)$, by the nonzero cohomology class of $w$. It preserves divisor products by Kahn's theorem. Thus $w$ and consequently $\alpha$ must be divisor products. The assertion for products follows from Theorem~\ref{E}, since the identity has a Lefschetz projector and the graph closure of a product is the product of the closures up to reordering.
\end{proof}

For example, take the Jacobian of a very general curve $C$ of genus $g\ge3$ and $\alpha=[C]-[-1]_*[C]$ in codimension $g-1$. Inversion preserves the even cohomology and acts trivially on divisor products modulo algebraic equivalence. It negates $\alpha$, which is nonzero modulo algebraic equivalence with rational coefficients by Ceresa \cite{Ceresa}. Thus the two graphs have different answers, also after taking the product with an elliptic curve, where the target has odd cohomology. The earlier Ceresa obstruction in \cite[\S3]{previous} is used here with matched Betti maps and cancellation under stabilization.

\section{Limitations and open problems}
The equivalence with the Hodge conjecture in Theorem~\ref{C} requires the indicated Hodge group and rational coefficients. The argument supplies no integral section and does not establish algebraicity of the quaternionic classes in arbitrary dimension. Can one exhibit a split graph with a Lefschetz projector on every quaternionic family without first producing a sign cycle? In Picard number greater than one, which simultaneous Schubert multiplicities can be realized by a single graph beyond the two targets in Theorem~\ref{B}? Theorem~\ref{D} treats prescribed Tate summands. For non-Tate summands Proposition~\ref{slope} and Theorem~\ref{filtration} give a test on $A^2$. Theorem~\ref{E} treats product inclusions. Which non-product inclusions admit a related cancellation argument? Which geometric hypotheses on a variety and its map give the required block memberships directly? The block criterion over $k$ in Corollary~\ref{ground} uses rational coefficients. It gives no integral classification, and it leaves open how to recognize these Chow equalities directly from the geometry of a general noncellular target.
\section{The radical and rational point symbols}
A point can act on the Chow groups of an abelian variety by translation. Its difference from the identity has two natural interpretations. One is an operator under composition, where arbitrary divisor correspondences can intervene between successive translations. The other is a degree-zero cycle under addition of points. We identify the exact range in which vanishing of the corresponding powers is equivalent.

Let $k$ be a field and $A/k$ an abelian variety of dimension $g>0$. Unless indicated otherwise, all Chow groups have rational coefficients and use rational equivalence over $k$. For an abelian variety $X$ of dimension $D$, let $B(X)\subset\CH^D(X\times X)$ be the span of ordinary products of $D$ divisor classes defined over $k$, with multiplication by composition. Write $N(X)$ for its Jacobson radical. For an abelian variety $Y$ let $R(Y)\subset\CH_0(Y)$ be the span of $[P]$ for $P\in Y(k)$, with Pontryagin multiplication $*$ induced by the group law. Its unit is $[0]$. Write $I(Y)=\ker(\deg|_{R(Y)})$ and $\delta(P)=[P]-[0]$. Neither algebra is enlarged by adjoining traces of products defined only over extensions.

Kahn's description of Lefschetz classes by Pontryagin products and his composition theorem \cite[Theorems~1--2 and Corollary~4.1]{Kahn} provide the setting. We use the identification of the radical filtration with the divisor weight filtration from Theorem~\ref{filtration} and Corollary~\ref{ground}. We pass from those weights to a vanishing test on zero-cycles. Our proof of the reverse implication uses simultaneous translations on both factors. This accounts for the square in the following formula.

\subsection*{Main results}
We first compare the two products for a single variety. The dimension cutoff will be essential.
\begin{introtheorem}[Comparison of powers]\label{uA}
For every abelian variety $X/k$ of dimension $D>0$ and every $1\le r\le D$,
\[
 N(X)^r=0\quad\Longleftrightarrow\quad I(X^2)^{*r}=0.
\]
For $r>D$ one always has $N(X)^r=0$.
\prooflink{ucompare}
\end{introtheorem}

The exterior product is written $\boxtimes$. For $r\ge1$ denote by $S_r(A)$ the span in $\CH_0(A^r)$ of
\[
 \delta(P_1)\boxtimes\cdots\boxtimes\delta(P_r),\qquad P_i\in A(k).
\]
We use $\ind N=\min\{j\ge1:N^j=0\}$. In particular the zero ideal has index one.
\begin{introtheorem}[One power detects all powers]\label{uB}
Let $A/k$ have dimension $g>0$, $r\ge1$ and $b=\lceil r/\min(g,2)\rceil$. Then
\[
 S_r(A)=0\quad\Longleftrightarrow\quad N(A^b)^r=0
 \quad\Longleftrightarrow\quad N(A^n)^r=0\ \text{for all }n\ge1.
\]
If $s=\dim_\Q(A(k)\otimes_{\Z}\Q)$ is finite, then
\[
 \ind N(A^n)\le 1+g\min(n,s)\qquad(n\ge1).
\]
\prooflink{udetect}
\end{introtheorem}

For elliptic curves the exterior products are alternating in points on equal factors. Gazaki and Love \cite{torsion,hyper} study rational-point products in connection with the Albanese kernel, including explicit vanishing results. Our use of these products keeps track of the number of available copies of each curve. Let $h(E)$ be the supremum of the positive integers $r$ with $S_r(E)\ne0$, with empty supremum zero. In the next result CM means complex multiplication over an algebraic closure.

\begin{introcorollary}[Separated elliptic factors]\label{uC}
Suppose $A/k$ is $k$-isogenous to $\prod_{i=1}^t E_i^{m_i}$ for elliptic curves $E_i/k$, $m_i\ge1$, and $\delta(P)\boxtimes\delta(Q)=0$ for $P\in E_i(k)$, $Q\in E_j(k)$ whenever $i\ne j$. For all $n\ge1$,
\[
 \ind N(A^n)=1+\min\left(ng,\ \max_{1\le i\le t}\min\{2nm_i,h(E_i)\}\right),
 \qquad h(E_i)\le\rk E_i(k).
\]
For $k=\Q$ and pairwise $\Q$-nonisogenous $E_i$, the mixed vanishing follows from the degree and addition assertion of \cite[Theorem~1.3]{ATC}. Assuming that assertion, a CM factor has $h(E_i)=\min(1,\rk E_i(\Q))$.
\prooflink{uell}
\end{introcorollary}

We treat the recent assertion in \cite{ATC} as an explicit input whose proof we have not independently verified. Only the arithmetic specialization of Corollary~\ref{uC} invokes it. We give the unconditional formula without mixed vanishing in Theorem~\ref{umulti}. The comparison concerns rational point products, a potentially proper part of the Albanese kernel. The comparison itself uses rational coefficients.

There is another source of uniform vanishing, independent of any reciprocity conjecture. Let $k$ have characteristic zero, $K=k(t)$, and $\pi:C\to\mathbb P^1_k$ be a finite map of degree $d$ from a smooth projective geometrically integral curve. Suppose $A/K$ becomes isomorphic over $k(C)$ to the base change of an abelian variety $A_0/k$. Fix such a group isomorphism. Each $P\in A(K)$ determines a morphism $f_P:C\to A_0$ by properness.

\begin{introtheorem}[One torsion fibre]\label{uD}
If every $f_P$ maps the support of a fixed geometric fibre of $\pi$ to torsion points, then
\[
 I(A^n)^{*d}=0,\qquad N(A^n)^d=0\qquad(n\ge1).
\]
In particular, for a quadratic twist by inversion along any double cover, both squares vanish on all powers. This applies also to products twisted along the same cover.
\prooflink{ucover}
\end{introtheorem}

Theorem~\ref{uspec} below extends this to finite flat covers in arbitrary
dimension under an explicit zero-cycle condition on the base. If the
specialized values are generated rationally by $s$ points under endomorphisms,
the exponent $d+gs$ suffices. The double-cover case is related to the hyperelliptic-point method of Gazaki and Love \cite[Lemmas~2.11--2.12]{hyper}. We give a bound over the field of definition, a degree-$d$ argument by Newton identities, and a rank-two example over the rationals where the two factors coincide. For the next theorem only, write $z(P,Q)=([P]-[0])\boxtimes([Q]-[0])$ with \emph{integral} coefficients.

\begin{introtheorem}[A self-product of rank two]\label{uE}
The non-CM curve
\[
 E/\Q:\quad Y^2=X^3+25X^2-25X
\]
has rank two. Its rational points $P=(5,25)$ and $Q=(5/4,25/8)$ generate a subgroup of finite index and $2z(P,Q)=0$. For the whole rational point group and the divisor algebras one has
\[
 S_2(E)=0,\qquad \ind N(E^n)=2\quad(n\ge1).
\]
The same rational conclusions hold for a rank-two family of varying $j$-invariant over a rational function field given in Proposition~\ref{ufamily}. Corollary~\ref{uprogression} gives infinitely many non-CM curves over $\Q$ with an independent pair satisfying the integral relation.
\prooflink{uexamples}
\end{introtheorem}

\section{Strategy for the point tests}
The top self-intersection of a symmetric polarization recovers the origin. Extracting coefficients after translation converts a Chow product of divisors into a product of point logarithms. In the opposite direction, the point ideal acts on every cycle. These are the two arrows entering Theorem~\ref{uA} in the diagram.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={draw,align=center,rounded corners=2pt,font=\small,inner sep=4pt,text width=3.5cm},ext/.style={dashed,draw=citeblue},main/.style={thick,fill=gray!10}]
\node[ext] (k) at (-4.55,0) {Kahn \cite{Kahn}\\Origin and divisors};
\node (p) at (0,0) {Corollary~\ref{ground}\\Weight filtration};
\node (l) at (-4.55,-1.65) {Lemma~\ref{ulogs}\\Point logarithms};
\node[main] (a) at (0,-1.65) {Theorem~\ref{uA}\\Comparison};
\node (v) at (4.55,-1.65) {Lemma~\ref{uslots}\\Coordinate expansion};
\node[main] (b) at (0,-3.3) {Theorem~\ref{uB}\\Detection and rank};
\node (i) at (-4.55,-3.3) {Lemma~\ref{uiso}\\Isogenies};
\node (m) at (-4.55,-5.1) {Theorem~\ref{umulti}\\Elliptic factors};
\node[main] (c) at (0,-5.1) {Corollary~\ref{uC}\\Separated factors};
\node[densely dotted,very thick,draw=BrickRed] (h) at (4.55,-5.1) {Conditional \cite{ATC}\\Degree and addition};
\foreach \u/\v in {k/l,p/a,l/a,a/b,v/b,l/i,i/m,b/m,m/c,h/c} \draw[->] (\u)--(\v);
\draw[->] (a.south west)--(i.north east);
\node[main] (D) at (-4.55,-6.85) {Theorems~\ref{uD}, \ref{uspec}\\Fibre bounds};
\node (F) at (0,-6.85) {Point logarithms\\and Theorems~\ref{uA}, \ref{uB}};
\node[main] (E) at (4.55,-6.85) {Theorem~\ref{uE}\\Rank-two example};
\draw[->] (F)--(D); \draw[->] (F)--(E);
\end{tikzpicture}
\end{center}
Dashed boxes indicate external inputs, thick grey boxes the introductory conclusions and the dotted box the additional arithmetic assumption. Theorem~\ref{uB} also uses Lemma~\ref{ulogs} directly. The isogeny argument carries the comparison to the elliptic product.

\section{Translations and two multiplications}\label{ucompare}
For an abelian variety $Y$ of dimension $d>0$ fix a symmetric ample divisor $H$ over $k$ and put $c=\deg(H^d)$. Such a divisor is obtained by adding an ample divisor to its pullback under inversion. By \cite[Theorem~1 and Lemma~2.4]{Kahn},
\[
 H^d=c[0].
\]
Indeed the origin is a symmetric Lefschetz class by pushforward from the trivial abelian variety and the multiplication eigenvalue in top codimension. The two sides have equal degree, and symmetric divisor products inject into numerical classes. Write $t_P$ for translation by $P$ and $D_P=t_{-P}^*H-H$. This is additive in $P$ by the theorem of the square and belongs to $\Pic^0(Y)$.

\begin{lem}[Point logarithms]\label{ulogs}
There is an additive map $\lambda:Y(k)\to I(Y)$ with
\[
 [P]=\exp_*\lambda(P),\qquad
 \lambda(P_1)*\cdots*\lambda(P_r)
 =\frac{d!}{c(d-r)!}\,H^{d-r}D_{P_1}\cdots D_{P_r}\quad(1\le r\le d).
\]
Longer products vanish. The $r$th ideal power is spanned by products of at least $r$ such logarithms.
\end{lem}
\begin{proof}
For any list of rational points, the polynomial identity on integer tuples
\[
 [\textstyle\sum_i u_iP_i]=c^{-1}(H+\textstyle\sum_i u_iD_{P_i})^d
                    =[u_1P_1]*\cdots*[u_rP_r]
\]
comes from translating the origin and from the definition of $*$. Define $\lambda(P)$ by the linear coefficient of $[uP]$. Interpolation puts it in $R(Y)$ and its degree is zero. The coefficient of $u$ for $P+Q$ gives additivity. Taking the coefficient of $u_1\cdots u_r$ proves the formula and vanishing for $r>d$. Repeating $P$ in all slots shows that the coefficient of $u^j$ in $[uP]$ equals $\lambda(P)^{*j}/j!$, also for $j=0$ with unit $[0]$. Set $u=1$. As $I(Y)$ is spanned by the $\delta(P)$, expanding their products gives the last claim. All comparisons use polynomials over $\Q$, including in positive characteristic.
\end{proof}

We now pass to $Y=X^2$, $d=2D$. The precise input from Corollary~\ref{ground} is
\begin{equation}\label{ufil}
 N(X)^r=\bigoplus_{j=r}^{D}B_j(X),
\end{equation}
where $B_j(X)$ is the span of products with $j$ algebraically trivial and $D-j$ symmetric divisors. In particular the right side vanishes above $D$. The formula uses ordinary $k$-divisors throughout.

\begin{proof}[Proof of Theorem~\ref{uA}]
Suppose $N(X)^r=0$ with $r\le D$. For any $r$ points the product $H^{D-r}D_{P_1}\cdots D_{P_r}$ is in $B_r(X)$ and vanishes by \eqref{ufil}. Multiply by $H^D$ and apply Lemma~\ref{ulogs}. All length-$r$ logarithm products vanish and associativity kills the longer products.

Conversely suppose $I(Y)^{*r}=0$. It suffices to kill $L^j H^{D-j}$ for arbitrary $j\ge r$ up to $D$, $L\in\Pic^0(Y)(k)$ represented by a divisor and symmetric ample $H$. Indeed polarization recovers mixed products by taking coefficients in sums of divisors. For the symmetric factors one can first add an integer multiple of a fixed symmetric ample divisor, then interpolate from sufficiently large multiples. Denominators can be cleared. The polarization homomorphism is an isogeny, hence $D_P=qL$ for some $P\in Y(k)$ and positive integer $q$, by an inverse up to multiplication over $k$.

Let $*$ also denote the action on all Chow groups by pushforward along addition. Since $[P]*Z=t_{-P}^*Z$, we have
\[
 (H+u q L)^D=[uP]*H^D
 =\sum_{a=0}^{r-1}\frac{u^a}{a!}\lambda(P)^{*a}*H^D.
\]
The coefficient of $u^j$ on the left is $\binom Dj q^j L^j H^{D-j}$ and on the right it is zero. This proves the required vanishing by \eqref{ufil}, completing Theorem~\ref{uA}.
\end{proof}

\section{The finite test and the rank bound}\label{udetect}
We isolate the difference between placing points on separate coordinates and allowing several points to occupy one coordinate. A homomorphism $f:Y\to Z$ induces a unital algebra map $f_*:R(Y)\to R(Z)$ sending $[P]$ to $[f(P)]$. It respects $\lambda$ by coefficient extraction.

\begin{lem}[Coordinate expansion]\label{uslots}
If $S_r(A)=0$, then $I(A^m)^{*r}=0$ for every $m\ge1$. The converse holds for any one $m\ge r$.
\end{lem}
\begin{proof}
For a coordinate embedding $e_i:A\to A^m$ put $z_{i,P}=(e_i)_*\delta(P)$. For $P=(P_1,\ldots,P_m)$,
\[
 \delta(P)=\mathop{*}_{i=1}^m([0]+z_{i,P_i})-[0].
\]
Each surviving term contains at least one $z$. Any product of $r$ such $z$'s is the pushforward of the corresponding exterior product on $A^r$ under the sum of the chosen coordinate maps, even for repeated coordinates. Thus $S_r(A)=0$ kills every product of $r$ differences. Conversely take the first $r$ distinct coordinates. Projecting their product to $A^r$ recovers the exterior product, since the extra factors are origins.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{uB}]
By the lemma and Theorem~\ref{uA}, vanishing of $S_r(A)$ gives vanishing on all powers. This includes $b$, for which $gb\ge r$ and $2b\ge r$. Hence Theorem~\ref{uA} applied to $A^b$ and the converse in Lemma~\ref{uslots} recover $S_r(A)=0$.

Now pick $P_1,\ldots,P_s\in A(k)$ whose images are a rational basis. By additivity the logarithms on $A^m$ are linear combinations of $(e_i)_*\lambda(P_j)$. Fix $P\in A(k)$ and use the diagonal map $\Delta:A\to A^{g+1}$. Then
\[
 \Delta_*[uP]=[uP]^{\boxtimes(g+1)}.
\]
The left side has degree at most $g$ in $u$. Apply on each factor the operator subtracting pushforward by the constant zero map from the identity. The right side becomes $\delta(uP)^{\boxtimes(g+1)}$, whose coefficient of $u^{g+1}$ is $\lambda(P)^{\boxtimes(g+1)}$. Thus this exterior product vanishes. A product of more than $gs$ coordinate logarithms repeats one basis point at least $g+1$ times, so it vanishes by pushing forward this identity under coordinate addition. For $s=0$ all logarithms are already zero. Lemma~\ref{ulogs} now gives $I(A^m)^{*(gs+1)}=0$ for every $m$. Together with the dimension cutoff this proves Theorem~\ref{uB}.
\end{proof}

The bound also admits a refinement by endomorphisms. If $A(k)\otimes\Q$ is generated by $s'$ points over $\operatorname{End}_k(A)\otimes\Q$, the same argument replaces $s$ by $s'$. Indeed one applies the relevant endomorphism in each coordinate before adding. Clearing denominators is legitimate by additivity of the logarithm.

\begin{lem}[Isogenies]\label{uiso}
A $k$-isogeny $f:Y\to Z$ induces an isomorphism $R(Y)\to R(Z)$ preserving the point ideal. In particular the indices of $N(Y)$ and $N(Z)$ agree.
\end{lem}
\begin{proof}
For a positive integer $q$ the pushforward by multiplication by $q$ acts by $q^a$ on products of $a$ logarithms. These products, including the empty product, span by Lemma~\ref{ulogs} and have lengths bounded by the dimension. The operator is therefore invertible, with inverse given by a polynomial taking $q^a$ to $q^{-a}$ for all these lengths. Composing $f$ in both orders with an isogeny inverse up to multiplication proves the assertion, since all maps preserve degree. Apply this also to $f\times f$ and use Theorem~\ref{uA}.
\end{proof}

\section{Elliptic factors and arithmetic input}\label{uell}
Let $E/k$ be an elliptic curve with its chosen origin. Lemma~\ref{ulogs} in dimension one gives $\delta(P)=\lambda(P)$, so the class is additive in $P$. The diagonal argument of Theorem~\ref{uB} gives $\delta(P)\boxtimes\delta(P)=0$. Consequently the symbol on $E^r$ factors through
\[
 \bigwedge^r(E(k)\otimes\Q)\longrightarrow\CH_0(E^r).
\]
Indeed fixing the other entries and expanding the repeated entry $P+Q$ gives the sign change for a transposition. This proves the rank bound on $h(E)$. A non-torsion point gives a nonzero length-one class by the identification of degree-zero divisor classes with $E(k)$ after tensoring with $\Q$.

For curves $E_1,\ldots,E_t$ and a tuple $\mathbf a=(a_1,\ldots,a_t)$ of nonnegative integers let $W(\mathbf a)$ be the image of the product map
\[
 \bigotimes_{i=1}^t\bigwedge^{a_i}(E_i(k)\otimes\Q)
 \longrightarrow \CH_0\left(\prod_{i=1}^t E_i^{a_i}\right)
\]
given by exterior products of the differences. The empty product is nonzero. Put $|\mathbf a|=\sum_i a_i$.

\begin{thm}[Formula with mixed symbols]\label{umulti}
If $A$ is $k$-isogenous to $\prod_i E_i^{m_i}$ with $m_i>0$ and $g=\sum_i m_i$, then for every $n\ge1$
\[
 \ind N(A^n)=1+\min(ng,M_n),\qquad
 M_n=\max\{|\mathbf a|:0\le a_i\le2nm_i,\ W(\mathbf a)\ne0\}.
\]
\end{thm}
\begin{proof}
Use Lemma~\ref{uiso} to work on the product. The logarithms on $A^{2n}$ are sums of coordinate logarithms by additivity. Two logarithms in the same elliptic coordinate have zero product by Lemma~\ref{ulogs}. With distinct coordinates their product is a class defining $W(\mathbf a)$ pushed forward by inserting origins. This pushforward is injective by projection to the selected coordinates. Thus $M_n$ is precisely the greatest nonzero product length on the square. If a product is nonzero, every subproduct is nonzero by associativity. Theorem~\ref{uA} therefore truncates the greatest length at $ng$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{uC}]
Mixed vanishing makes $W(\mathbf a)$ zero whenever two entries of $\mathbf a$ are positive, since every generating exterior product then contains a vanishing pair. A nonzero symbol on a single curve has nonzero subproducts. Thus the maximum in Theorem~\ref{umulti} is $\max_i\min(2nm_i,h(E_i))$.

For the specialization over $\Q$ assume \cite[Theorem~1.3]{ATC}. On $E\times F$ for curves nonisogenous over $\Q$, or both having geometric CM, it asserts injectivity and surjectivity of degree and addition on rational zero-cycle classes with target $\Q\oplus(E(\Q)\otimes\Q)\oplus(F(\Q)\otimes\Q)$. The cycle
\[
 [(P,Q)]-[(P,0)]-[(0,Q)]+[(0,0)]
\]
has degree and both sums zero. Injectivity kills it for distinct isogeny classes, and for $F=E$ with CM. In the latter case every symbol of length at least two vanishes. The length-one calculation finishes Corollary~\ref{uC}.
\end{proof}

\section{Vanishing from one torsion fibre}\label{ucover}
The key input is that all points in a moving fibre can be added \emph{as cycles}, including after applying arbitrary integer multiples on the abelian variety. In this section the field and the covering are as in Theorem~\ref{uD}.

\begin{proof}[Proof of Theorem~\ref{uD}]
Consider a point $P$ on $A^n(K)$ and use the coordinatewise morphism $f_P:C\to A_0^n$. Pass to a finite extension $L/K$ splitting the generic fibre and containing fields of definition of the chosen fibre and all its points. Over $L$, the moving fibre over $t$ has $d$ points $x_1,\ldots,x_d$, the first realizing the chosen embedding $k(C)\hookrightarrow L$. This fibre is linearly equivalent on $C_L$ to the chosen fibre with its multiplicities, since both are pullbacks of rational points of the projective line over $L$. Write $P_j=f_P(x_j)$, so $P_1$ represents the original point under the chosen trivialization. Push the equivalence along $[m]\circ f_P$ for every integer $m$. By Lemma~\ref{ulogs} a torsion point has logarithm zero and hence class $[0]$ over rational coefficients. Consequently
\[
 \sum_{j=1}^d [mP_j]=d[0],\qquad
 \sum_{j=1}^d \lambda(P_j)^{*a}=0\quad(a\ge1).
\]
The second identity is the coefficient of $m^a$ multiplied by $a!$. In the commutative Pontryagin algebra put $u_j=\lambda(P_j)$. If $e_i$ is the $i$th elementary symmetric polynomial in the $u_j$, with $e_0=[0]$, Newton's identity reads
\[
 i e_i=\sum_{a=1}^i(-1)^{a-1}e_{i-a}*\sum_{j=1}^d u_j^{*a}.
\]
Thus $e_1,\ldots,e_d$ all vanish. Evaluating $\prod_j(T-u_j)=T^d$ at $u_1$ gives $u_1^{*d}=0$.

Logarithms commute with field extension and group isomorphisms by coefficient extraction. Pullback to $L$ is injective on rational Chow groups by pushforward and division by $[L:K]$. Thus $\lambda(P)^{*d}=0$ over $K$. Substitute $\sum_i m_iP_i$ for $P$ and take the coefficient of $m_1\cdots m_d$. By additivity this kills $d!$ times every $d$-fold logarithm product. Lemma~\ref{ulogs} gives the assertion about $I$. Applying this to $A^{2n}$ and using Theorem~\ref{uA}, including its dimension cutoff, proves the assertion about $N$.

For a quadratic twist by inversion, descent identifies the maps $f_P$ with maps satisfying $f_P\circ\iota=-f_P$, where $\iota$ is the involution of $C$. Any ramification point has image killed by two. There is ramification by Riemann--Hurwitz. The same argument applies coordinatewise to a common twist of a product. This proves Theorem~\ref{uD}.
\end{proof}

The same proof applies to a Galois cover with twisting action on $A_0$ by group automorphisms. It suffices that at a geometric branch point the inertia subgroup fixing a point above it have finite common fixed subgroup in $A_0$. Indeed the section map is equivariant, so its value there belongs to this finite subgroup. Transitivity on the geometric fibre gives the same conclusion at every point above that branch point. In particular this holds if an inertia element $\sigma$ acts with $1-\sigma$ an isogeny.

\subsection{Specialization of finite rank over a higher-dimensional base}
The same argument measures the extra cost of a fibre whose images
are not all torsion. Only a relation of zero-cycles between two
fibres is needed, so the base need not be a curve.

\begin{thm}[Finite-rank specialization]\label{uspec}
Let $Y\to B$ be finite flat of degree $d$ between smooth projective
geometrically integral varieties over a field $k$ of characteristic
zero. Write $K=k(B)$ and let $A/K$ of dimension $g$ become constant
with model $A_0/k$ over $k(Y)$. Assume the maps
$f_P:Y\to A_0$ associated to $P\in A(K)$ extend everywhere.
Fix a geometric point $b$ of $B$. Suppose that, over a finite
extension of $K$ containing the relevant fields of definition,
the generic point of $B$ and $b$ become rationally equivalent
as zero-cycles on the base change of $B$. This holds for
$B=\mathbb P^m_k$ by the line through the two points.

Suppose the values $f_P(x)$ at all geometric points $x$ of
the fibre at $b$, as $P$ varies, lie after rationalization in the
span of $s$ points of $A_0(\bar k)$ over
$\operatorname{End}_{\bar k}(A_0)\otimes\Q$. Then, for every $n\ge1$,
\[
           I(A^n)^{*(d+gs)}=0,\qquad N(A^n)^{d+gs}=0 .
\]
\end{thm}
\begin{proof}
Fix a point $P$ of $A^n(K)$ and enlarge the finite extension
to split both fibres and define the finitely many generators
and endomorphisms needed for its coordinates. Flat pullback gives
equal fibre cycles in the Chow group. Write $u_j$ for the logarithms
of their images on the generic side, with $u_1$ corresponding to
$P$, and $v_j$ on the special side, counting multiplicity. Push
forward by all integer multiples of the coordinate map, as above.
All power sums agree. Thus in the Pontryagin ring, Newton identities
give
\[
          \prod_{j=1}^d(T-u_j)=\prod_{j=1}^d(T-v_j).
\]
Let $J$ be the ideal generated by the $v_j$ in the rational point
algebra of the constant power over the extension. The diagonal
calculation in Theorem~\ref{uB} gives $J^{gs+1}=0$. Indeed every
$v_j$ is a sum of pushed logarithms of the $s$ generators under
endomorphisms followed by coordinate inclusions. Each product of
$gs+1$ terms has $g+1$ copies of some generator before these maps,
so vanishes by the same exterior product identity.

Putting $T=u_1$ expresses $u_1^d$ as a sum of terms in
$J^i u_1^{d-i}$ for $1\le i\le d$, with powers now taken under
Pontryagin product. Repeated substitution for every remaining power
of exponent at least $d$ gives
\[
                 u_1^m\in\sum_{j=0}^{d-1} J^{m-j}u_1^j
                 \qquad(m\ge d).
\]
Every substitution lowers the exponent and preserves the sum of
exponent and ideal order. At $m=d+gs$ every term vanishes.
Transfer back and polarize exactly as in Theorem~\ref{uD}. This
proves both assertions. The extension used in the proof may vary
with the point because the exponent is uniform.
\end{proof}

For example, with number field constants and a fibre over an
algebraic point, all specialization values lie in $A_0(k')$ for
one finite extension $k'/k$ defining the fibre points, since the
maps are defined over $k$. Mordell--Weil gives a finite $s$.
The bound uses the specialization image, which can have smaller
rank than the rational points over the function field.

\subsection{Branch points and integral symbols}
We return to a double cover of the projective line and keep track of
the degree of the field extension before taking rational coefficients.

\begin{cor}[An integral bound for pairs]\label{uint}
Let $C\to\mathbb P^1_k$ be a double cover as above. Let $e$ denote the gcd of the degrees over $k$ of the closed branch points. For two elliptic curves twisted along this cover and arbitrary $K$-points $P,Q$ on the respective twists,
\[
                    2e\,z(P,Q)=0
\]
in the integral Chow group of the product over $K$.
\end{cor}
\begin{proof}
Write $C$ birationally as $v^2=D(x)$. Over $K$ take the smooth projective model $C'$ of $D(t)u^2=D(x)$. The odd maps defining the points descend to maps from $C'$ into the two twists. Indeed over $K(\sqrt{D(t)})$ substitute $v=u\sqrt{D(t)}$ and use the twist identification on the target. Both changes of sign cancel by oddness. At $(t,\pm1)$ the values are $(P,Q)$ and $(-P,-Q)$.

Over the residue field of a branch point, extended by $t$, this pair of points on $C'$ is linearly equivalent to twice the ramification point. Its two images $T,T'$ are killed by two. Push forward to the product and apply in each coordinate the identity minus pushforward by its constant zero map. We obtain
\[
 z(P,Q)+z(-P,-Q)=2z(T,T')=0.
\]
Here the identification of the degree-zero Chow group of an elliptic curve with its group of points makes $z$ bilinear integrally. The left side is $2z(P,Q)$. Transfer back to $K$ multiplies by the branch degree. Taking the gcd proves the assertion.
\end{proof}

\section{Rank-two self-products}\label{uexamples}
To obtain a varying elliptic curve as well as an arithmetic fibre, we use two projections of a reciprocal sextic. The first calculation is over an arbitrary field of characteristic zero. Set
\[
 F_b(X)=X^3-bX^2+bX,\qquad
 D_b(x)=F_b(1+x^2)=(1+x^2)\big((1+x^2)^2-bx^2\big).
\]
For $b\ne0,4$, the sextic has distinct roots. Indeed the quadratic in $x^2$ has discriminant $b(b-4)$, constant term one and value $b$ at $-1$. Given $s\ne0$ with $d=D_b(s)\ne0$, put $h=1+s^2$. On $E_{b,d}:dY^2=F_b(X)$ the two points
\[
 P_s=(h,1),\qquad Q_s=(h/s^2,s^{-3})
\]
satisfy $2z(P_s,Q_s)=0$. To verify this, the smooth projective curve $dv^2=D_b(x)$ has two maps to $E_{b,d}$, given by
\[
 (1+x^2,v),\qquad (1+x^{-2},v/x^3).
\]
Reciprocity of the sextic gives the second map, and both extend by properness. At $x=s$ they give the displayed pair and its negative. At $x=0$ the second map takes both geometric points to the origin, by its pole in the $X$-coordinate. The fibres at $s$ and zero are linearly equivalent. Projecting the pushed-forward equivalence onto the product of degree-zero parts as in Corollary~\ref{uint} proves the assertion, even if the fibre at zero is nonsplit. Indeed every closed point supported on the first axis is killed by that projection.

\begin{prop}[A varying rank-two family]\label{ufamily}
Let $s\in\Q\setminus\{0,1,-1\}$ and $b$ be indeterminate. The above curve over $\Q(b)$ has rank two even over $\overline\Q(b)$, and $P_s,Q_s$ span the rationalized group over both fields. It has nonconstant $j$-invariant. The rational point symbols of length two vanish and every power has radical of index two.
\end{prop}
\begin{proof}
We use the fibre table and Shioda--Tate formula of \cite[Table~1 and Corollary~6.13]{SS}. Write $b_0=h^2/s^2$, so $d=h(h^2-bs^2)$ has its simple zero at $b_0\ne0,4$. In coordinates $(x',y')=(dX,d^2Y)$ the equation is
\[
 (y')^2=(x')^3-bd(x')^2+bd^2x',\qquad
 c_4=16 b(b-3)d^2,\qquad
 \Delta=16 b^3(b-4)d^6 .
\]
The value $j=256(b-3)^3/(b-4)$ varies. The relatively minimal elliptic surface is rational since one can solve the original equation for $b$,
\[
 b=\frac{h^3Y^2-X^3}{X-X^2+hs^2Y^2}.
\]
Over the algebraic closure of the constant field the only singular fibres are
\[
\begin{array}{c|cccc}
 b&0&4&b_0&\infty\\ \hline
 v(\Delta)&3&1&6&2\\
 \text{type}&\mathrm{III}&\mathrm I_1&\mathrm I_0^*&\mathrm I_2\\
 \text{components minus one}&1&0&4&1.
\end{array}
\]
Indeed $c_4$ has respective orders $1,0,2,0$ since $b_0>4$, and at infinity the integral coordinates are $x'/b^2,y'/b^3$. Each discriminant order is below twelve, ensuring minimality. The rational surface has Picard number ten, also obtained by summing the fibre Euler numbers to twelve and using rationality. Hence the rank is $10-2-1-4-1=2$.

For independence work over $\overline\Q(b)$. The only nonzero rational two-torsion point is $T=(0,0)$ since $b(b-4)$ is nonsquare. There is no rational point of order four. Indeed doubling on $y^2=x^3+ax^2+cx$ gives
\[
 x(2R)=\frac{(x(R)^2-c)^2}{4y(R)^2}
\]
away from two-torsion. Here $c=bd^2$ is nonsquare, so $2R=T$ is impossible. At the simple zero of $d$, adjoin $\sqrt d$ and specialize on the untwisted curve $Y_0^2=F_b(X)$ with $Y_0=\sqrt d\,Y$. This curve has good reduction there. The involution of the ramified extension acts by negation on points coming from the twist and trivially on the residue field. Specialization of such points therefore lands in the two-torsion. The images of $P_s,Q_s$ are distinct nonzero two-torsion points with $X$-coordinates $h,h/s^2$.

Suppose a primitive integral combination $mP_s+nQ_s$ is torsion. Its specialization is either zero or the specialization of $T$, since the odd part specializes to zero and the two-primary part has order at most two. The first case would force both coefficients even. In the second case both are odd and $mP_s+nQ_s$ equals $T$ up to odd torsion. Apply the square-class map on the monic model, given by $x'$ off the origin and $T$, by $1$ on the origin and $bd^2$ on $T$. This is a homomorphism. For a nonvertical line $y'=ux'+v$ the product of its three intersection abscissas is $v^2$ if $v\ne0$, and the product of the two remaining abscissas is $bd^2$ if $v=0$. Vertical lines give inverse points with equal abscissa. The map therefore kills odd torsion. The product of $dh$ and $dh/s^2$ is square, whereas $bd^2$ is not. This contradiction proves independence. The symbol identity, alternation and bilinearity now give $S_2=0$. Theorems~\ref{uA} and~\ref{uB} and the nonzero rank give the asserted index.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{uE}]
Set $s=2$ and $b=-25$. Now $h=5$, $d=625$ and replacing $Y$ by $25Y$ as the ordinate identifies $E_{b,d}$ with the curve of the statement. The two points are exactly $P$ and $Q$, so the preceding fibre calculation gives $2z(P,Q)=0$ integrally. The rational number $256(-28)^3/(-29)$ is nonintegral. Since a CM $j$-invariant is an algebraic integer, the curve is non-CM.

For the rank upper bound use two-isogeny descent as recalled in \cite[\S2]{DMP}. For $y^2=x^3+ax^2+cx$ the other curve has parameters $-2a,a^2-4c$. If $\alpha$ and $\alpha'$ denote the square-class maps used in Proposition~\ref{ufamily} on the two curves, then $2^{\rk E(\Q)+2}=|\operatorname{im}\alpha|\,|\operatorname{im}\alpha'|$. Here the parameters are $(25,-25)$ and $(-50,725)$. A prime away from $c$ occurs with even valuation in a nonzero abscissa. Indeed for positive valuation the linear term has strictly smallest valuation, and for negative valuation the cubic term does. The first image is therefore contained in $\{1,-1,5,-5\}$. On the second curve the cubic is strictly negative for negative $x$, so the image is contained in $\{1,5,29,145\}$. This gives rank at most two.

To see independence, all three primes below are of good reduction. We list the counts of abscissas with a nonzero square value and a zero value of the cubic, respectively, and the resulting group order.
\[
\begin{array}{c|rrr|cc}
 p&\text{square}&\text{zero}&\#E(\mathbb F_p)&mP&mQ\\ \hline
 7 &4&3&12&-&-\\
 17&9&1&20&(16,7)&0\\
 37&19&1&40&(28,35)&(27,23)
\end{array}
\]
In the last two rows $m=\#E(\mathbb F_p)/5$. The counts follow by evaluating $x(x^2+25x-25)$ for $0\le x<p$, and the coordinates by repeated doubling with slope $w=(3x^2+50x-25)/(2y)$ and new coordinates $x'= w^2-25-2x$, $y'=w(x-x')-y$, taking a vertical tangent to the origin. In the last row $mQ=2mP$. Reduction at seven is injective on rational five-primary torsion, so there is none. The two projections in the table therefore kill all rational torsion. A primitive integral relation $uP+vQ$ modulo torsion would imply $u=0$ and $u+2v=0$ modulo five, an impossibility. Thus the rank is two and these points span after tensoring with $\Q$. Alternation and bilinearity show that $S_2(E)=0$, and Theorems~\ref{uA} and~\ref{uB} give the index as in Proposition~\ref{ufamily}.
\end{proof}

The integral bound here concerns the indicated pair. Passing to a rational basis of the Mordell--Weil group gives the conclusion for all pairs only with rational coefficients. Theorem~\ref{uE} uses neither the mixed vanishing hypothesis nor \cite{ATC}.

\begin{cor}[Independent pairs over the rationals]\label{uprogression}
Fix $s=2$. For every integer $b\equiv-25\pmod{7\cdot17\cdot37}$ the curve $E_{b,d}/\Q$ with $d=5(25-4b)$ is non-CM and has an independent pair $P_2,Q_2$ with $2z(P_2,Q_2)=0$. These curves represent infinitely many geometric isomorphism classes.
\end{cor}
\begin{proof}
For the three primes, $d\equiv625$ is a unit. The curves with the indicated points therefore have the same good reductions as in the proof of Theorem~\ref{uE}, using $25Y$ as the reduced ordinate. The independence argument and the reciprocal sextic identity both apply. Since $b-3$ and $b-4$ are coprime, integrality of $j$ would force $b-4$ to divide $256$. This is impossible for $b=-25$ and also for all other terms of the progression, where $|b-4|>256$. Finally the nonconstant rational function $j(b)$ has finite fibres.
\end{proof}

This argument controls a plane of points. It supplies no rank upper bound throughout the progression. When a specialized rank exceeds two, a further independent point need not be covered by the displayed relation.

\section{Boundary cases and open questions}
For a single elliptic curve of rank one over any field, $\ind N(E^n)=2$ for every $n\ge1$. At rank zero the radical vanishes. At rank two choose points $P,Q$ forming a rational basis. For every $n\ge2$ the index is three precisely when $\delta(P)\boxtimes\delta(Q)\ne0$ and is two otherwise. At $n=1$ the index is always two in rank two. This last power alone cannot distinguish the two alternatives.

The cutoff in Theorem~\ref{uA} cannot be dropped. Over $\C$, the sharpness result of Theorem~\ref{filtration} gives $N(E^2)^2\ne0$ for every elliptic curve. Theorem~\ref{uB} implies $S_2(E)\ne0$, so $I(E^2)^{*2}\ne0$ by Lemma~\ref{uslots}, whereas $N(E)^2=0$.

For an arbitrary non-CM elliptic curve over $\Q$ of rank at least two, do all rational-point symbols of length two vanish? Equivalently, is $N(E^2)^2=0$? The cited degree and addition assertion does not cover this self-product. Under that assertion an affirmative answer for each such curve would force square-zero radicals on all powers of all products of elliptic curves over $\Q$. The full Albanese kernel also involves closed points over extensions. The rational-point test does not imply its vanishing. For a simple higher-dimensional abelian variety, which additional endomorphisms or cycle relations lower the uniform bound of Theorem~\ref{uB}?

\section*{Code and reproducibility}
The function \texttt{fibres} in \path{code/check_specializations.py}
recounts the three finite-field fibres in the proof of Theorem~\ref{uE}
and tests the reciprocal identity on 944 integer pairs. The output is
recorded in \path{code/specializations.txt}. The script does not compute
the rational rank or certify an equality of Chow classes.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908747}{10.5281/zenodo.25908747}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The arguments are presented for independent review. No formal verification is claimed.

\end{document}